\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=27mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Localized vorticity blowup for the three-dimensional Euler equations via Lagrangian packets},
 pdfsubject={Incompressible Euler equations, singularity formation and terminal regularity}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\dd}{\mathrm d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ee}{\mathrm e}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\as}{\operatorname{asym}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\ax}{\operatorname{ax}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cC}{\mathcal C}
\newcommand{\res}{\mathcal R}
\newcommand{\PP}{\mathbb P}
\newcommand{\La}{\mathcal L}
\newcommand{\NN}{\mathcal N}
\newcommand{\avg}[1]{\langle #1\rangle}
\newcommand{\pa}{\partial}
\newcommand{\kt}{k_{\mathrm{old}}}
\newcommand{\RR}{{\mathcal R}_f}
\newcommand{\fr}{\mathfrak r}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\Lip}{\operatorname{Lip}}
\begin{document}
\title[Localized vorticity blowup by Lagrangian packets]{Localized vorticity blowup for the three-dimensional Euler equations via Lagrangian packets}
\author{fu}
\date{December 25, 2026}

\begin{abstract}
We construct a smooth, compactly supported initial velocity for the
unforced three-dimensional Euler equations on Euclidean space. The
vorticity at the origin tends to infinity at the accumulation time
$T$ of a sequence of shear amplifications. The velocity converges in every
H\"older space of exponent strictly between zero and one, and its
limit fails to be Lipschitz at the origin. The flow and its inverse
extend continuously to the terminal time. The central vorticity has a
lower envelope of order $(T-t)^{-2}[\log(1/(T-t))]^{24}$,
yet exceeds every fixed inverse power of the remaining time along
a subsequence. The construction uses a finite iteration of mean and
oscillatory sources, a correction by the Cauchy invariants in three
particle labels, and a shifted ray for which the transformed amplitude
equation has a positive potential.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Consider the unforced incompressible Euler equations
\begin{equation}\label{eq:euler}
 \pa_t u+(u\cdot\nabla)u=-\nabla p,\qquad \Div u=0,\qquad
 u(0,x)=u_0(x),\qquad x\in\R^3 .
\end{equation}
We use the pressure gradient obtained by orthogonal projection onto
gradients in $L^2(\R^3)$. Write $\omega=\curl u$, and let $T_{\max}$
denote the maximal forward lifespan in the class of solutions smooth
in all Sobolev orders. We ask how the large gradients in a sequence
of smooth Euler flows can be detected in the solution from the limit
of their initial data. Two issues arise. The limiting solution could
in principle cease to be smooth before the chosen observation times
accumulate. Even if it survives that long, vorticities of consecutive
waves could cancel between observations.

\begin{theorem}\label{thm:main}
There exists a real odd divergence-free
$u_0\in C_c^\infty(\R^3;\R^3)$ supported in the closed ball of radius
two with the following properties. There is a sequence of activation
times $0=t_0<t_1<\cdots$ from the construction in
Section~\ref{sec:iteration} for which
\begin{equation}\label{eq:terminal}
 0<T:=\lim_{j\to\infty}t_j=T_{\max}<\infty,
 \qquad \lim_{t\uparrow T}|\omega(t,0)|=\infty .
\end{equation}
For $\tau=T-t$ one has
\begin{align}
 0&<\liminf_{t\uparrow T}
       \frac{\tau^2|\omega(t,0)|}{[\log(1/\tau)]^{24}}<\infty,
       \label{eq:envelope}\\
 \limsup_{t\uparrow T}\tau^d|\omega(t,0)|&=\infty
                     \quad\text{for every real }d>0 .\label{eq:fast}
\end{align}
There is a terminal velocity $u_T$ such that $u(t)\to u_T$ in
$C^{0,\sigma}(\R^3)$ for every $0<\sigma<1$. It satisfies
\begin{equation}\label{eq:nolip}
 u_T(0)=0,\qquad \limsup_{x\to0}\frac{|u_T(x)|}{|x|}=\infty .
\end{equation}
On each region $|x|\ge r>0$, the velocity, the pressure gradient
and $\pa_t u$ converge uniformly with every fixed number of spatial
derivatives as $t\uparrow T$.

The particle map $X(t,\cdot)$ and its inverse converge uniformly to
mutually inverse homeomorphisms of $\R^3$. The initial label zero
is the only label $a$ for which
$\sup_{0\le t<T}|\nabla u(t,X(t,a))|=\infty$.
\end{theorem}

The H\"older norm here is the sum of the supremum norm and the
global H\"older seminorm. The time $T$ in \eqref{eq:terminal} is
specified by the recursively constructed sequence. We do not
prescribe its numerical value. The power $24$ in \eqref{eq:envelope}
comes from the chosen scales. In particular, these assertions concern
one construction and give no universal rate for Euler singularities.

\subsection{Relation to earlier work}
The starting point is the construction of OpenAI \cite{O}, which gives
finite lifespan for smooth compactly supported data on $\R^3$.
The proof there compares finite-stage solutions with a hypothetical
solution through the accumulation time, obtaining an upper bound for
the lifespan in \cite[Eq.~(6.6)]{O}. Zheng \cite{Z} gives a detailed
exposition of that construction. We use the same underlying shear
amplification, the transported normal, the endpoint action and the
localization of the initial mean velocity. The use of Lagrangian
coordinates already appears in \cite{O}. On the three-dimensional
torus, Alp\"oge, Buckmaster and Coiculescu
\cite[Theorem~1.1]{ABC} obtain blowup of vorticity at the origin,
bounded velocity and smooth spatial convergence away from the
origin. The domain and the compact support requirement here are
different.

We derive the packet and amplification estimates needed
below. The analytic steps differ from the expansion and correction in
\cite[Section~3]{O}. We solve successively for two sources on
decreasing Gevrey radii. We then restrict to the physical phase and
control the exact Euler flow using a div--curl estimate for gradients
in the approximate particle coordinates. The Cauchy formulation used
in this step is classical, see for instance \cite{ZF}. For the wave
model in \cite[Eqs.~(4.20)--(4.21)]{O}, we shift the ray and use
a change of dependent variable and time to obtain a scalar equation
whose potential is bounded below by two. The shift is a sufficient
choice for the estimates. We make no claim that it is necessary.

\subsection{How the limiting singularity is identified}
Up to its activation time each wave has a small velocity gradient
at every physical point. The sum of all
future increments is therefore small on any fixed interval ending
before $T$. This permits construction of the limiting solution on
the entire half-open interval. During the transition from one shear
to the next, the incoming vorticity has a large positive component
along a direction determined by the older flow. The outgoing
vorticity is initially negligible and later has a nonnegative
component in the same direction. The estimate is uniform in the
transition time. This is the step that yields the limit in
\eqref{eq:terminal}.

Sections~\ref{sec:setup}--\ref{sec:correction} construct a single
exact perturbation. Section~\ref{sec:rays} supplies its growing ray.
Section~\ref{sec:iteration} makes the choices recursively and
constructs the limiting initial datum. Section~\ref{sec:terminal}
proves the terminal assertions, including the two different
asymptotic regimes in \eqref{eq:envelope}--\eqref{eq:fast}.

\section{The packet estimate}\label{sec:setup}

\subsection{Conventions and local estimates}
We write vector gradients with the component index first, so that
$(\nabla u)_{ij}=\pa_j u_i$, and use the Euclidean operator norm on
matrices unless otherwise specified. In $L^2$ inner products and
Fourier identities we use the Euclidean norm on vectors and the
Hilbert--Schmidt norm on matrices. Component sums in derivative
series are equivalent up to dimensional constants. We write $\sym A=(A+A^T)/2$.
Inequalities between symmetric matrices are in the quadratic-form
sense. Constants denoted by $C$ may change from line to line. The
relations $\lesssim$ and $\asymp$ are uniform in the parameters under
discussion. All logarithms are natural.

We use the classical local existence and uniqueness theorem in
$H^s(\R^3)$ for divergence-free data, persistence of higher regularity
and the estimate
\begin{equation}\label{eq:energy}
 \frac{\dd}{\dd t}\|u(t)\|_{H^s}
 \le C_s\|\nabla u(t)\|_\infty\|u(t)\|_{H^s},
 \qquad s\ge4\text{ an integer}.
\end{equation}
See \cite[Chapter~3]{MB}. Inequalities for norms at their zeros are
understood using upper derivatives. In particular a bounded gradient
on a bounded time interval permits smooth continuation from smooth
data by the local existence time at order four. A smooth velocity in
this class generates an onto volume-preserving diffeomorphism by
the trajectory equation. Uniqueness preserves oddness, since
$-u(t,-x)$ is another solution with the same initial velocity when
$u_0$ is odd.

Let an odd smooth solution, called the parent, have particle map
$X$ on $[0,S]$, where $0<S\le1$. Thus $X(0,a)=a$ and
$X_t(t,a)=u(t,X(t,a))$. For a length $0<\ell\le1$, set $y=a/\ell$
and write
\[
 F(t,y)=(D_aX)(t,\ell y),\quad
 M(t,y)=(\nabla u)(t,X(t,\ell y)),\quad
 H(t,y)=(\nabla^2p)(t,X(t,\ell y)).
\]
Time differentiation in these variables keeps the label fixed. Then
$F_t=MF$, $F_{tt}=-HF$, $F(0)=I$ and $\det F=1$. Fix $d_0\ge1$,
let $\mathcal P\ge2$, and assume that for every integer $j\ge0$,
\begin{equation}\label{eq:parent}
 \sum_{|I|=j}\sup_{0\le t\le S}
 \|\pa_a^I(X-\id,X_t,X_{tt})(t)\|_{H^6_a}
 \le \mathcal P^{d_0(j+1)}(j!)^2 .
\end{equation}
Here and below $I$ is an ordered word of coordinate indices. Norms
of tuples sum the component norms.

\subsection{Radii and polynomial costs}
On $\R^3$ or $\R^3\times\T$, where $\T=\R/(2\pi\mathbb Z)$, put
\begin{equation}\label{eq:norm}
 \|f\|_{\rho,w}=\sum_{j\ge0}\frac{\rho^j}{(j!)^2}
    \sum_{|I|=j}\sup_{0\le t\le S}
       w(t)^{-1}\|\pa^I f(t)\|_{H^6} .
\end{equation}
The weight $w$ is positive and omitted if it equals one. We use
essential suprema for measurable time dependence. For a multiplier
replace $H^6$ by $W^{6,\infty}$. Angular averages are identified with
functions on $\R^3$. The algebra property of $H^6$, the multiplier
bound and
\[
 \binom jl\frac{(l!)^2((j-l)!)^2}{(j!)^2}=\binom jl^{-1}
\]
give product estimates with multiplied time weights. Angular
averaging, subtraction of the mean and the zero-mean angular
primitive are bounded, by the Fourier series in the angle.
For $0<d<\rho\le1$,
\begin{equation}\label{eq:radius}
 \|\pa f\|_{\rho-d,w}\le Cd^{-2}\|f\|_{\rho,w}.
\end{equation}
Indeed the shifted coefficient is bounded by
$\rho^{-1}(j+1)^2(1-d/\rho)^j\le C d^{-2}$. This also proves
the multiplier version.

A bound $\mathcal P^C$ in the packet construction allows the
exponent to depend only on $d_0$, the fixed cutoffs and the
dimensions. A subscript $C_d$ additionally permits dependence on a
fixed derivative order. Neither exponent may depend on the stage
or on a series truncation. By \eqref{eq:parent}, Sobolev embedding
and $\ell\le1$, the multiplier norms of $F,F_t,F_{tt}$ are
$\le\mathcal P^C$ at a common radius $\mathcal P^{-C}$. Fixed
derivative shifts are harmless since $(j+b)!/j!\le C_b^{j+1}$.
The cofactor formula gives the same bounds for $F^{-1}$, hence
also for $M,H$ and $K=F^TF$, with $K\ge\mathcal P^{-C}I$.
A positive definite compression of $K$ to any fixed plane has a
similarly bounded inverse. To see this, write $A$ for the
compression and differentiate $AA^{-1}=I$. Through order six,
the spectral bound gives polynomial bounds recursively. At higher
orders commute a word past $A$ and use the product rule in
$W^{6,\infty}$. After summation up to any cutoff, terms with a
positive derivative on $A$ have coefficient bounded by
$\mathcal P^C\sum_{l\ge1}(\rho\mathcal P^C)^l$ times the truncated
norm of $A^{-1}$. Decrease the radius until this factor is at most
$1/2$.

\subsection{Action, normal and amplitude}
Fix a unit vector $n$ and a $3$-by-$2$ matrix $R$ with orthonormal
columns spanning $n^\perp$. Let $m=F^{-T}n$. Choose
$0\le t_0<S$, $0<\delta\le1$, $\alpha>0$ and impose
\[
 S^{-1},\,\ell^{-1},\,\delta^{-1}\le\mathcal P^{d_0},
 \qquad t_0^{-1}\le\mathcal P^{d_0}\quad\text{if }t_0>0 .
\]
Assume $H\le K_+ I$ on the whole interval and
\[
 \sym M(0,y)\ge
 \begin{cases}-B_cI,&|\ell y|<r_c,\\-B_eI,&|\ell y|\ge r_c.\end{cases}
\]
Here $0<r_c<1/4$ and $K_+,B_c,B_e,L$ are nonnegative. With the
absolute cutoff constants $C_1,C_2$ of \eqref{s:localization} require
\begin{equation}\label{eq:coerc}
 K_+S^2/2+B_eS+C_2B_cr_c^3S\le1/2,\qquad
 C_1B_c\le L\le\mathcal P^{d_0}.
\end{equation}
When a global lower bound $-B_e I$ is available, we omit the
interior condition and put $B_c=0$ in \eqref{eq:coerc}.

For $t_0>0$ choose one vector $\xi_T\in\R^2$ independent of the
label, with $|\xi_T|\le\mathcal P^{d_0}$. At each label use the
stationary path for the action
\begin{equation}\label{eq:action}
 \int_0^{t_0}(|\eta_t|^2-\eta\cdot H\eta)\,\dd t,\qquad
 \eta=FR\xi,\qquad \xi(0)=0,\quad \xi(t_0)=\xi_T .
\end{equation}
The positivity on zero-endpoint variations and uniqueness are proved
in Section~\ref{sec:sources}. Put $v=FR\xi_t$ on this history
interval. For $t_0=0$ choose a constant unit $v(0)\perp n$.
On the forward interval use
\begin{equation}\label{eq:ray}
 v_t=-Mv+2m\,\frac{m\cdot Mv}{|m|^2},\qquad m_t=-M^Tm.
\end{equation}
In particular $m\cdot v=0$. Suppose that on $|y|\le1/2$ the
forward propagator in the coordinates $R^TF^{-1}v$ has norm at most
$\mathcal P^{d_0}g(t)/g(s)$ for $t_0\le s\le t\le S$.
Here $g$ is positive and continuous, $g(t_0)=1$ and
$\sup_{[t_0,S]}\alpha g\le\mathcal P^{d_0}$.

\begin{proposition}\label{prop:packet}
Under these hypotheses there exist $Q,k_0$ depending only on $d_0$
and the fixed cutoffs such that, whenever $k\ge k_0$ and
$\mathcal P^Q\le k^{1/1024}$, there is a smooth odd exact Euler
solution $u_+$ on $[0,S]$ with particle map $Y$. Write
$\lambda=\ell/k$. With the cutoffs and profile of
\eqref{s:profile}, at $x=X(t,\ell y)$ and $\theta=kn\cdot y$ one has
\begin{align}
 \nabla u_+-\nabla u
   &=\alpha\chi(y) v\otimes m\,f_\delta'(\theta)
                         +O(k^{-1/4}),\label{eq:grad}\\
 \nabla^2p_+-\nabla^2p
   &=-2\alpha\chi(y)(m\cdot Mv)
       \frac{m\otimes m}{|m|^2} f_\delta'(\theta)
                         +O(k^{-1/4}).\label{eq:hess}
\end{align}
Both errors are uniform in time and space. Moreover,
\begin{equation}\label{eq:mapdiff}
 \sup_{[0,S]}\big(\|Y-X\|_{L^\infty_a}
       +\|u_+-u\|_{L^\infty_x}\big)\le\lambda\mathcal P^C .
\end{equation}
The child satisfies \eqref{eq:parent} with $\mathcal P^{d_0}$
replaced by $k^{100}$. Write
$u_+(0)-u(0)=u_{\rm hi}+u_{\rm lo}$. The two fields are supported
respectively in $|a|\le\ell/2$ and $|a|\le2$, with
\begin{equation}\label{eq:data}
 \|u_{\rm hi}\|_{H^d}\le\alpha(k/\ell)^d\mathcal P^{C_d},
 \qquad
 \|u_{\rm lo}\|_{H^d}\le k^{-2}\ell^{-d}\mathcal P^{C_d}
\end{equation}
for every fixed integer $d\ge0$. The low part vanishes if $L=0$.
\end{proposition}

There is no lower bound on $\alpha$ in terms of $\mathcal P$.
The number $100$ is an absolute output exponent. The choice of $Q$
will dominate finitely many fixed polynomial losses, including the
losses in returning this exponent. It need not dominate $C_d$
simultaneously for all $d$ in \eqref{eq:data}. A further consequence
of the proof, the exterior bound \eqref{c:exterior}, will be used for
smooth convergence off the origin.

\section{An approximate packet by finite iteration of two sources}\label{sec:sources}

We begin the proof of Proposition~\ref{prop:packet}. The endpoint action
and the localization of the initial velocity follow the construction
in \cite{O}. Here we use two linear problems with prescribed sources
and iterate the sources themselves. The mean equation will have a
small dependence on its own source only after angular averaging.
The iteration stops at a finite order. Section~\ref{sec:correction}
will remove the resulting defect.

\subsection{An independent phase and the momentum equation}

Fix an even Gevrey class two function $0\le\chi\le1$ supported in
$|y|<1/2$, equal to one near zero. Take a second even cutoff
$0\le\psi\le1$ of the same class supported in $(-1,1)$, with
$\psi(0)=1$. Such cutoffs can be formed by integrating and multiplying
rescaled copies of $\exp(-1/x)$ on $x>0$, extended by zero to the left.
Indeed, Cauchy's inequalities on the circle of radius $x/2$ about $x$
give the derivative bound
$j!(2/x)^j\exp(-c/x)\le C^{j+1}(j!)^2$.

Use $\avg{\cdot}$ for normalized angular integration on $\T$ and
extend $\psi(\theta/\delta)$ periodically from $[-\pi,\pi]$. Define
the odd periodic function $f_\delta$ by
\begin{equation}\label{s:profile}
 b_\delta=\avg{\psi(\theta/\delta)},\qquad
 f_\delta'(\theta)=
 \frac{\psi(\theta/\delta)-b_\delta}{\delta(1-b_\delta)} .
\end{equation}
The right hand side is even with zero mean. As
$0\le b_\delta\le\delta/\pi$, we have
$-C\le f_\delta'\le\delta^{-1}$ and
$f_\delta'(0)=\delta^{-1}$. The derivative bounds on the cutoffs
and $\delta^{-1}\le\mathcal P^{d_0}$ give
$\|\chi f_\delta\|_\rho\le\mathcal P^C$ at some
$\rho=\mathcal P^{-C}$. All radii chosen below depend only on the
indicated bounds, uniformly in the choice of the ray.

Write
\[
 \kappa=k^{-1},\qquad \lambda=\ell\kappa,\qquad
 D=\kappa\nabla_y+n\pa_\theta,\qquad
 \Omega=F^TF_t-F_t^TF .
\]
The symmetry of $H$ and $F_{tt}=-HF$ imply $\Omega_t=0$. With
$K=F^TF$ introduce the time operator
\[
 \La z=Kz_t+2F^TF_tz=(Kz)_t+\Omega z .
\]
For fields $z,\pi$ of $(t,y,\theta)$ set
\begin{equation}\label{s:ansatz}
 (\bar u-u,\bar p-p)(t,X(t,\ell y))
   =(\lambda Fz,\lambda^2\pi)(t,y,kn\cdot y).
\end{equation}
On this graph the scalar gradient $\lambda\nabla_x$ acts by
$F^{-T}D$. The Piola identity and $\det F=1$ give
$\Div_x\bar u=D\cdot z$ there. Define
$\res=\pa_t\bar u+(\bar u\cdot\nabla_x)\bar u+\nabla_x\bar p$.
Then
\begin{align}
 \res(t,X(t,\ell y))&=\lambda(F^{-T}\mathcal E)(t,y,kn\cdot y),
 \label{s:residual}\\
 \mathcal E&=\La z+D\pi+(z\cdot D)(Kz)
       -\frac{\kappa}{2}\big[z^T(\pa_{y_i}K)z\big]_{i=1}^3 .
 \label{s:momentum}
\end{align}
Indeed, material differentiation along the parent gives
$\lambda(F_tz+Fz_t)$. Transport of the parent by the increment
adds $\lambda MFz=\lambda F_tz$. For the quadratic term, after
multiplication by $F^T/\lambda$, the difference between
$(z\cdot D)(Kz)$ and $F^T(z\cdot D)(Fz)$ has component
\[
 \kappa\sum_j z_j(\pa_{y_j} F_{\cdot i})\cdot Fz
 =\kappa\sum_j z_j(\pa_{y_i}F_{\cdot j})\cdot Fz
 =\frac{\kappa}{2}z^T(\pa_{y_i}K)z .
\]
This computation uses that $F$ is a gradient.

Take $\avg A=0$, $n\cdot A=0$ and an angle-independent
$B$ with $\Div_y B=0$. Use the zero-mean angular primitive to set
\begin{equation}\label{s:split}
 \begin{aligned}
 C(A)&=\pa_\theta^{-1}\big((n\cdot\nabla_y)A-n\Div_y A\big),\\
 z&=A+\kappa(C(A)+B),\qquad \mu=n\cdot(C(A)+B).
 \end{aligned}
\end{equation}
We have $\Div_y C(A)=0$ and $n\cdot\pa_\theta C(A)=-\Div_y A$.
Consequently $D\cdot z=0$ and $n\cdot z=\kappa\mu$ identically on
the product space. Split $\pi=\pi_o+\pi_b$ into its zero-mean and
mean parts and write
\begin{equation}\label{s:nonlinearity}
 \NN(A,B)=(z\cdot\nabla_y+\mu\pa_\theta)(Kz)
             -\tfrac12\big[z^T(\pa_{y_i}K)z\big]_{i=1}^3 .
\end{equation}
Equation~\eqref{s:momentum} becomes
\begin{equation}\label{s:splitdefect}
 \mathcal E=\La A+n\pa_\theta\pi_o+
 \kappa\big(\La B+\nabla_y\pi_b+\La C(A)+\nabla_y\pi_o+\NN(A,B)\big).
\end{equation}
In particular the normal transport carries the same small factor
as the slow spatial derivatives.

\subsection{The mean problem and its initial boundary condition}

Write $\PP$ for the orthogonal projection onto the space
$L^2_{\rm sol}(\R^3)$ of solenoidal vector fields. Fix an even
Gevrey class two cutoff $\chi_o$ equal to one on the unit ball
and zero outside the ball of radius two. With $N=(-\Delta_y)^{-1}$
define
\[
 Tw=\curl_y\big[\chi_o(\ell y)N\curl_y w\big],\qquad A_c=TT^* .
\]
The operators are initially defined on smooth test fields. The identity
\[
 Tw=\chi_o(\ell y)\PP w+
       \nabla_y[\chi_o(\ell y)]\times N\curl_y w
\]
extends $T$ to a bounded operator on $L^2$, uniformly in $\ell$.
Indeed $\|N\curl_y w\|_6\le C\|w\|_2$ by the homogeneous Sobolev
inequality, and the $L^3$ norm of the cutoff gradient is invariant
under this scaling. Here and below a single numerical subscript on
a norm denotes a Lebesgue exponent. The range of $T$ is solenoidal
and supported in $|\ell y|\le2$.

For $w\in L^2_{\rm sol}$ we have
$T^*w=N\curl_y(\chi_o(\ell y)\curl_y w)$ in distributions.
Indeed the curl is self-adjoint on test fields and commutes with
$N$. In the inner ball we have $-\Delta T^*w=\curl\curl w
=-\Delta w$ by solenoidality. Thus $w-T^*w$ is harmonic on
$|\ell y|<1$. The interior mean-value
bound there gives
$\sup_{|\ell y|<1/4}|w-T^*w|\le C\ell^{3/2}\|w\|_2$.
Integration over the smaller ball yields the constants in
\eqref{eq:coerc}, independent of $\ell$ and $r_c$,
\begin{equation}\label{s:localization}
 \int_{|\ell y|<r_c}|w|^2\,\dd y
 \le C_1\|T^*w\|_2^2+C_2 r_c^3\|w\|_2^2 .
\end{equation}

We allow an offset $h$ in the initial condition to handle derivatives
of the localization operator. For the actual mean solution $h=0$.

\begin{lemma}\label{s:meanlemma}
Let $f\in L^\infty_tL^2_y$ and $h\in L^2_{\rm sol}$. There is a
unique solution, with pressure determined up to a spatial constant,
of
\begin{equation}\label{s:mean}
 \begin{aligned}
 \La B+\nabla_y\pi_b&=f,\qquad \Div_yB=0,\\
 b_t&=B,\qquad b(S)=0,\qquad B(0)-L A_c b(0)=h
 \end{aligned}
\end{equation}
in the class $B\in W^{1,\infty}_tL^2_y$,
$\nabla_y\pi_b\in L^\infty_tL^2_y$. It satisfies
\begin{equation}\label{s:offset}
 \|(B,B_t,\nabla_y\pi_b)\|_{L^\infty_tL^2_y}
 \le\mathcal P^C\big(\|f\|_{L^\infty_tL^2_y}+\|h\|_2\big).
\end{equation}
\end{lemma}

\begin{proof}
On $H^1_t L^2_{\rm sol}$ with terminal trace zero use the equivalent
norm $\|b_t\|_{L^2_t L^2_y}$. Denote spatial pairings by $(\ ,\ )$
and set
\[
 \mathcal B(b,d)=
 \int_0^S\big[(Kb_t,d_t)-(\Omega b_t,d)\big]\,\dd t
       +L(A_c b(0),d(0)).
\]
This form is bounded by the coefficient estimates and the trace
inequality $\|d(0)\|_2\le\sqrt S\,\|d_t\|_{L^2_tL^2_y}$.
To compute its diagonal, put $C_F=F^TF_t$. For arbitrary paths on
an interval $[s_1,s_2]$ expansion and integration by parts give
\begin{align}
 &\int_{s_1}^{s_2}\big[((Fb)_t,(Fd)_t)-(HFb,Fd)\big]\,\dd t
 \notag\\
 &\hspace{9mm}=\int_{s_1}^{s_2}\big[(Kb_t,d_t)-(\Omega b_t,d)\big]\,\dd t
                  +[(C_F b,d)]_{s_1}^{s_2} . \label{s:action}
\end{align}
Indeed $(C_F)_t=F_t^TF_t-F^THF$ is symmetric. Subtracting the
boundary derivative from the expanded integrand leaves the cross
term $(b_t,\Omega d)=-(\Omega b_t,d)$. The identity also holds
pointwise in $y$ with Euclidean pairings.

Set $E_0=\int_0^S\|(Fb)_t\|_2^2\,\dd t$. As $Fb$ vanishes at $S$,
$\int_0^S\|Fb\|_2^2\,\dd t\le S^2 E_0/2$ and
$\|b(0)\|_2^2\le S E_0$. The initial term in $\mathcal B(b,b)$
from \eqref{s:action} is $+(M(0)b(0),b(0))$. Applying
\eqref{s:localization} to $b(0)$ gives
\[
 \begin{aligned}
 \mathcal B(b,b)\ \ge{}&
  \big(1-K_+ S^2/2-B_eS-C_2 B_c r_c^3 S\big)E_0\\
 &+(L-C_1B_c)\|T^*b(0)\|_2^2
 \ \ge\ \tfrac12 E_0 .
 \end{aligned}
\]
Differentiating $b=F^{-1}(Fb)$ shows that
$\|b_t\|_{L^2_tL^2_y}^2\le\mathcal P^C E_0$.
Lax--Milgram now gives a unique $b$ satisfying
\[
 \mathcal B(b,d)=-\int_0^S(f,d)\,\dd t-(h,d(0))
\]
and a bound on $\|B\|_{L^2_tL^2_y}$ by the right hand side of
\eqref{s:offset}.

Interior tests give $(\PP KB)_t=\PP(f-\Omega B)$ in distributions.
On $L^2_{\rm sol}$ the operator $\PP K$ is coercive with lower
bound $\mathcal P^{-C}$. Its inverse and the time derivative of
its inverse are bounded by $\mathcal P^C$, the latter by the
inverse differentiation rule. Hence $B\in H^1_tL^2_y$ and
\[
 \PP K B_t=\PP(f-2F^TF_t B).
\]
Integrating the weak equation by parts now gives the boundary
pairing $(-B(0)+LA_cb(0),d(0))=-(h,d(0))$, since $K(0)=I$.
Every term in this trace identity is solenoidal. Finally
$\nabla_y\pi_b=f-\La B$ exists by orthogonal projection.
For any Hilbert space $\mathcal H$ and $U\in H^1(0,T;\mathcal H)$
we have
\begin{equation}\label{s:trace}
 \sup_{[0,T]}\|U(t)\|_{\mathcal H}
 \le T^{-1/2}\|U\|_{L^2_t\mathcal H}
      +T^{1/2}\|U_t\|_{L^2_t\mathcal H}.
\end{equation}
This follows by integrating from a time at which the norm is at
most its root mean square. Apply it to $B$ with $T=S$, then use
the projected equation once more for $B_t$ and the pressure formula
for $\nabla_y\pi_b$. This proves \eqref{s:offset}.
\end{proof}

\subsection{The transverse problem and the history trace}

For an angular source $d$ of zero mean supported in $|y|\le1/2$ solve
\begin{equation}\label{s:osc}
 \La A+n\pa_\theta\pi_o=\kappa d,\qquad n\cdot A=0,\qquad
 \avg A=\avg{\pi_o}=0 .
\end{equation}
Write $K_R=R^TKR$ and $\Omega_R=R^T\Omega R$. The transverse
equation and pressure recovery are
\begin{align}
 K_R\pa_t(R^TA)+2R^TF^TF_tA&=\kappa R^Td,\label{s:transverse}\\
 \pa_\theta\pi_o&=n\cdot(\kappa d-\La A).\label{s:recover}
\end{align}
If $t_0>0$, prescribe $A=Rb_t$ on $[0,t_0]$ with
\[
 b(0)=0,\qquad b(t_0)=\alpha e,\qquad
 e(y,\theta)=\chi(y) f_\delta(\theta)\xi_T .
\]
Here $b$ is a two-component path independent of the displacement in
\eqref{s:mean}. For $t_0=0$ prescribe $A(0)=\alpha Re$ with
$e=\chi f_\delta R^Tv(0)$. In both cases continue
\eqref{s:transverse} forward from the attained trace at $t_0$.
Let
\[
 \gamma(t)=\begin{cases}
 \alpha &0\le t\le t_0,\\
 \alpha g(t)&t_0\le t\le S .
 \end{cases}
\]
The two expressions agree at activation. In particular
$\sup\gamma\le\mathcal P^{d_0}$. For any spatial norm $E$ abbreviate
$\|U\|_{L^\infty_\gamma E}=\sup_t\gamma(t)^{-1}\|U(t)\|_E$,
with the essential supremum when appropriate.

We claim the following estimate, also valid with arbitrary
zero-mean endpoint data $e$ supported in the same ball,
\begin{equation}\label{s:oscbase}
 \|(A,A_t,\pi_o)\|_{L^\infty_\gamma L^2}
 \le\mathcal P^C
   \big(\|e\|_2+\kappa\|d\|_{L^\infty_\gamma L^2}\big).
\end{equation}
For positive $t_0$ the weak equation on the history interval has
the form of $\mathcal B$ with $K_R,\Omega_R$ in place of $K,\Omega$,
no boundary penalty, and tests vanishing at both endpoints. Its
right hand side is minus the integral of $\kappa R^Td$ against the
test. The spatial pairing now includes $\theta$. On zero-endpoint
paths \eqref{s:action} applied to $Rb$ gives coercivity since
$K_+t_0^2/2\le1/2$. The conversion of the energy of $FRb$ to a
bound on $b_t$ uses $b=R^TF^{-1}(FRb)$.
Divide the equation by $\alpha$ and subtract the lift $te/t_0$
from $b/\alpha$. The derivative of the lift has $L^2_tL^2$ norm
$t_0^{-1/2}\|e\|_2$, and $\|d/\alpha\|_{L^\infty_tL^2}$ on this
interval is bounded by $\|d\|_{L^\infty_\gamma L^2}$.
Lax--Milgram gives the claimed bound first for $A/\alpha$ in
$L^2_tL^2$. Equation~\eqref{s:transverse} gives the same bound
for $A_t/\alpha$. Apply \eqref{s:trace} with $T=t_0$ and return
to \eqref{s:transverse} to obtain the two time suprema.

The same history argument works separately at each $(y,\theta)$.
Uniqueness and linearity therefore preserve support and zero angular
mean. For $t\ge t_0$ the homogeneous evolution of $R^TA$ is precisely
the propagator in Proposition~\ref{prop:packet}. In fact, writing
$v=FA$ for a homogeneous solution gives
$v_t+Mv\parallel m$, and differentiating $m\cdot v=0$ yields
\eqref{eq:ray}. Conversely \eqref{eq:ray} with $m\cdot v=0$
gives the homogeneous transverse equation. Variation of constants
on the support thus gives
\[
 \frac{\|A(t)\|_2}{\gamma(t)}
 \le\mathcal P^C\left(\frac{\|A(t_0)\|_2}{\alpha}
       +\kappa\int_{t_0}^t\frac{\|d(s)\|_2}{\gamma(s)}\,\dd s\right)
\]
by $g(t)\gamma(s)/g(s)=\gamma(t)$. Use
\eqref{s:transverse} for $A_t$ and the zero-mean angular primitive
in \eqref{s:recover} for $\pi_o$. This completes
\eqref{s:oscbase} without a derivative of $g$ or a lower bound on
$\alpha$. For smooth sources the same differential equation holds
on the two sides of $t_0$, so the derivatives agree there.

Denote the solution with $d=0$ and the prescribed primary data by
$(A_0,\pi_{o,0})$. The action identity shows that
\[
 A_0=\alpha\chi F^{-1}v f_\delta
\]
with $v$ as in Proposition~\ref{prop:packet}. We record separately
a bound for this $v$ without the cutoffs. If the right hand side of
\eqref{eq:parent} is $D_0^{j+1}(j!)^2$, then for $t_0>0$
\begin{equation}\label{s:history}
 \sup_{0\le t\le t_0,\,y\in\R^3}
 \big(|v|+|\nabla_a v|\big)
 \le C(1+D_0+t_0^{-1}+|\xi_T|)^C .
\end{equation}
Here $\nabla_a$ differentiates in the original label $a=\ell y$.
Indeed the pointwise history equation with endpoint $\xi_T$ has
coefficients and inverse bounds polynomial in $1+D_0$ by
\eqref{eq:parent}. Its derivative in $a$ has zero endpoint data
and forcing
$-(\pa_a K_R)\xi_{tt}-2R^T\pa_a(F^TF_t)R\xi_t$
for each coordinate derivative. The undifferentiated estimate
bounds both factors $\xi_t,\xi_{tt}$, and the same history estimate
applied once more proves \eqref{s:history}. This argument uses only
the history coercivity and no forward propagator.

\subsection{A common radius for both linear estimates}

\begin{lemma}\label{s:inverse}
There exists $\sigma_0=\mathcal P^{-C}$ such that at every
$0<\rho\le\sigma_0$ the solutions of \eqref{s:mean} with $h=0$
and of \eqref{s:osc} satisfy
\begin{align}
 \|(B,B_t,\nabla_y\pi_b)\|_\rho
       &\le\mathcal P^C\|f\|_\rho,\label{s:meanest}\\
 \|(A,A_t,\pi_o)\|_{\rho,\gamma}
       &\le\mathcal P^C(1+\kappa\|d\|_{\rho,\gamma}).
       \label{s:oscest}
\end{align}
The constant term in \eqref{s:oscest} is absent for differences
with the same primary data.
\end{lemma}

\begin{proof}
For an ordered word $I$ of length $j$ let $\mathrm{ad}_I$ denote
successive commutation with the specified coordinate derivatives.
In $\mathrm{ad}_I T$ the cutoff is replaced by
$\pa^I[\chi_o(\ell y)]$, since derivatives commute with the Fourier
multipliers. The supremum of this derivative and the $L^3$ norm of
its gradient are at most $C^{j+1}(j!)^2$, by the scaling factor
$\ell^j\le1$. The argument for $T$ gives this bound in $L^2$
operator norm, and adjunction gives it for $T^*$. The product rule
for $TT^*$ and commutation of up to six additional derivatives imply
\begin{equation}\label{s:ad}
 \|\mathrm{ad}_I A_c\|_{H^q\to H^q}
 \le C^{j+1}(j!)^2,\qquad 0\le q\le6,\quad q\ \text{integer}.
\end{equation}
For the product, the sum for a split into $l$ and $j-l$ derivatives
has factorial weight $(j!)^2/\binom jl$. The additional derivatives
produce only fixed factorial shifts, absorbed by enlarging $C$.

Set $B_I=\pa^I B$, $b_I=\pa^I b$. Write $J\subseteq I$ for a
choice of positions, retaining the order in both subwords. The
mean problem for $B_I$ has forcing and boundary offset
\begin{equation}\label{s:commuted}
 \begin{aligned}
 f_I={}&\pa^I f-\sum_{\emptyset\ne J\subseteq I}
  \big[(\pa^J K)B_{I\setminus J,t}
       +2\pa^J(F^TF_t)B_{I\setminus J}\big],\\
 h_I={}&\pa^I h+
 L\sum_{\emptyset\ne J\subseteq I}
           (\mathrm{ad}_J A_c)b_{I\setminus J}(0).
 \end{aligned}
\end{equation}
The offset is solenoidal and
$b_{I\setminus J}(0)=-\int_0^S B_{I\setminus J}\,\dd t$.
In the transverse problem the commuted forcing is obtained by
replacing $f$ by $\kappa d$ and $B$ by $A$ in the first line.
There is no boundary commutator and the endpoint becomes $\pa^I e$.
All unknowns on the right have strictly fewer derivatives.

These differentiations can be justified before making any
uniform estimates. For the mean equation, subtract the original
problem from a spatial translate and divide by the translation
length. Keep the original coefficients on the left. Each additional
term contains a difference quotient of a coefficient times a
translated lower derivative. The translated boundary operator is
obtained by translating the cutoff in $T$ and $T^*$, so its
difference quotient is bounded by the corresponding first commutator
bound integrated along the translation. Applied to the equation
for a proper subword, this argument and \eqref{s:offset} bound the
next difference quotient, including its time derivative. Weak
limits give the distributional derivatives and \eqref{s:commuted},
with the trace also determined by the integral for $b(0)$.
Induction gives every required finite order. For the history equation
one may difference the pointwise coercive problems in the same way.
On the forward interval smooth dependence of the finite-dimensional
linear equation on its parameters gives differentiability for each
fixed set of data. We then apply the uniform propagator bound to
the differentiated equation on $|y|\le1/2$. All derivatives vanish
outside this ball. This avoids applying the propagator bound to
translated supports. Only smooth sources are needed in the iteration.

First apply \eqref{s:offset} and \eqref{s:oscbase} to all words of
length at most six. Induction in this fixed finite range, using
\eqref{s:commuted} and \eqref{s:ad}, replaces $L^2$ by $H^6$ in
both estimates at a cost $\mathcal P^C$, including the $H^6$ norm
of an arbitrary solenoidal offset. In the transverse estimate the
commutator sources have weight $\gamma$ and are estimated as the
full right hand side of \eqref{s:osc}, with no division by
$\kappa$. The estimates with $H^6$ as base norm now apply directly
to the differentiated equations for any word $I$.

For either equation let $U_j$ be the sum over words of length $j$
of the output time suprema in $H^6$, with the corresponding weight.
Let $D_j$ be the analogous sum for $f$ in the mean equation with
$h=0$, or for the pair $\kappa d,e$ in the transverse equation,
using the weight only on $\kappa d$. The multiplier bounds from
\eqref{eq:parent} and \eqref{s:ad} yield
\[
 U_j\le \mathcal P^C D_j+
   \mathcal P^C\sum_{l=1}^j
   \binom jl(\mathcal P^C)^l(l!)^2 U_{j-l}.
\]
The number of coordinate choices in the removed subword is at most
$4^l$ and is included in the coefficient. Multiply by
$\rho^j/(j!)^2$ and sum up to any finite cutoff. The multiplier
of the unknown sum is bounded by
$\mathcal P^C\sum_{l\ge1}(\rho\mathcal P^C)^l$, since the remaining
binomial factor is $\binom jl^{-1}$. Choose $\sigma_0$ small
enough that this is at most $1/2$ and that the series for $e$ costs
at most $\mathcal P^C$. Absorb and increase the cutoff to infinity.
For differences the endpoint is zero, proving the last assertion.
\end{proof}

For fixed parameters, smooth sources with values in all spatial
Sobolev orders give smooth outputs in the same sense. The bounds
on $B_t,A_t$ first give continuity of $B,A$ at every spatial
order. The projected mean equation gives continuity of $B_t$
in $L^2$ by inversion of $\PP K$ on the solenoidal subspace,
and then in each Sobolev order by commuting derivatives.
Equation \eqref{s:transverse} does the same for $A_t$, with a
common trace at activation. Repeating the time differentiation and
recovering the pressure terms proves the assertion. This applies
to every finite iterate below, without a uniform estimate for the
higher time derivatives.

\subsection{The two source updates}

Given $U=(f,d)$, solve the two linear problems with $h=0$ and the
prescribed primary endpoint. Define $\mathcal T(U)$ by
\begin{equation}\label{s:update}
 \begin{aligned}
 \mathcal T_b&=-\avg{\NN(A,B)},\\
 \mathcal T_o&=-\La C(A)-\nabla_y\pi_o-
                  \big(\NN(A,B)-\avg{\NN(A,B)}\big).
 \end{aligned}
\end{equation}
The oscillatory output has zero mean and is supported in $|y|\le1/2$.
Indeed, outside the support of the oscillations the nonlinearity is
independent of $\theta$. By \eqref{s:splitdefect},
\[
 \mathcal E=\kappa\big[(f-\mathcal T_b)+(d-\mathcal T_o)\big].
\]
The mean of the nonlinearity has the exact decomposition
\begin{equation}\label{s:average}
 \avg{\NN(A,B)}=\avg{\NN(A,0)}
 +\kappa^2\left[(B\cdot\nabla_y)(KB)
          -\tfrac12\big[B^T(\pa_{y_i}K)B\big]_{i=1}^3\right].
\end{equation}
To see this, write $z=\widetilde A+\kappa B$ with
$\widetilde A=A+\kappa C(A)$. Each mixed term contains exactly
one factor of zero angular mean. In particular
$(n\cdot B)\pa_\theta(K\widetilde A)$ has no small prefactor in
the oscillatory equation, yet vanishes on averaging.

Equip the pair with the weighted norm
\[
 \|U\|_\rho^\#=\|f\|_\rho+\sqrt\kappa\,\|d\|_{\rho,\gamma}.
\]
In the ball $\|U\|_\rho^\#\le k^{1/6}$ we have
$\kappa\|d\|_{\rho,\gamma}\le k^{-1/3}$. For two inputs in this
ball write $D_f=\|\Delta f\|_\rho$,
$D_d=\|\Delta d\|_{\rho,\gamma}$. For $0<l<\rho\le\sigma_0$
let $C_l=\mathcal P^C l^{-8}$ with a sufficiently large fixed
exponent. Then
\begin{align}
 \|\Delta\mathcal T_b\|_{\rho-l}
 &\le C_l\big(\kappa D_d+\kappa^2 k^{1/6}D_f\big),\label{s:diffb}\\
 \|\Delta\mathcal T_o\|_{\rho-l,\gamma}
 &\le C_l\big(\kappa(1+k^{1/6})D_d+D_f\big).\label{s:diffo}
\end{align}
Indeed, before taking additional derivatives, the transverse fields
in \eqref{s:oscest} cost $\mathcal P^C$ in weight $\gamma$, their
differences $\kappa\mathcal P^C D_d$. The corresponding mean
bounds are $\mathcal P^C k^{1/6}$ and $\mathcal P^C D_f$. In
\eqref{s:average} the product of two oscillatory factors can be
estimated without a weight by $\sup\gamma^2\le\mathcal P^{2d_0}$,
and the pure mean term carries $\kappa^2$. This proves the
coefficients in \eqref{s:diffb}. In the oscillatory output discard
one weight for two oscillatory factors and retain the full weight
for the oscillatory factor of a mixed term. Varying its mean
factor costs $D_f$ and varying its oscillatory factor costs at most
$\kappa k^{1/6}D_d$, up to polynomial factors. Pure mean terms
cancel. The linear terms in \eqref{s:update} use one additional
spatial derivative of $A,A_t$ or $\pi_o$. In \eqref{s:nonlinearity}
each $C(A)$ costs one derivative and transport costs one more.
Splitting the available decrease $l$ into four equal parts and
charging $C(l/4)^{-2}$ per derivative covers every product, including
derivatives of $K$. This proves both bounds.

In the variables $(D_f,\sqrt\kappa D_d)$ the matrix bounding
the output differences entrywise is
\[
 C_l\begin{pmatrix}
   \kappa^2 k^{1/6}&\sqrt\kappa\\
   \sqrt\kappa&\kappa(1+k^{1/6})
 \end{pmatrix}.
\]
Its column sums are at most $3C_l\sqrt\kappa$. The same product
estimates with $B=0$, $A=A_0$ give
\begin{equation}\label{s:iterate}
 \|\Delta\mathcal T\|^\#_{\rho-l}
       \le3 C_l\sqrt\kappa\,\|\Delta U\|^\#_\rho,\qquad
 \|\mathcal T(0)\|^\#_{\rho-l}\le3 C_l .
\end{equation}
The loss of radius in this estimate determines how many updates
can be made.

\subsection{Stopping the iteration and recovering the physical fields}

Set
\[
 N_*=\lfloor k^{1/128}\rfloor,\qquad
 l=\frac{\sigma_0}{2(N_*+2)},\qquad
 \sigma_i=\sigma_0-il .
\]
Then $3 C_l\le\mathcal P^C k^{1/16}\le k^{1/10}$ after increasing
$Q,k_0$ in Proposition~\ref{prop:packet}. In particular the factor
on differences is at most $k^{-2/5}\le k^{-1/3}$.
Starting with $U_0=0$, set $U_{i+1}=\mathcal T(U_i)$ for
$0\le i\le N_*$. Since
$k^{1/10}+k^{-1/3}k^{1/6}\le k^{1/6}$ for large $k$,
\eqref{s:iterate} maps each ball into the next one. Using
$\|U_{i-1}\|^\#_{\sigma_i}\le\|U_{i-1}\|^\#_{\sigma_{i-1}}$
at the comparison step gives inductively
\[
 \|U_{i+1}-U_i\|^\#_{\sigma_{i+1}}\le k^{1/10-i/3}.
\]
Use $U_{N_*}$ to construct the fields. The last update measures
their residual. Since $\sigma_{N_*+1}>\sigma_0/2$, removing the
weights costs at most $C\mathcal P^{d_0}k^{1/2}$, where the constant
allows us to extend the mean as an angle-independent function.
We obtain for an absolute $c>0$
\begin{equation}\label{s:defect}
 \|\mathcal E\|_{\sigma_0/2}\le\epsilon,\qquad
 \epsilon=\exp(-cN_*\log k).
\end{equation}

The original ball is too large for the coefficient estimates needed
in the particle comparison. Estimate $U_1,U_2$ again using the
three radii $\sigma_0,3\sigma_0/4,\sigma_0/2$. Each of their
individual source norms, $\|f\|$ and $\|d\|$ with the latter in
weight $\gamma$, costs at most $\mathcal P^C$ by
\eqref{s:meanest}--\eqref{s:oscest} and the products in
\eqref{s:update}. Both radius gaps have polynomial inverse and
the linear solutions are independent of the estimating radius.
For the remaining differences, undo only the factor $\sqrt\kappa$
in the pair norm. Their total cost at $\sigma_0/2$ is at most
\[
 k^{1/2+1/10}\sum_{i=2}^{N_*-1} k^{-i/3}\le2 k^{-1/15}.
\]
Thus with $\rho_*=\sigma_0/2$ we have
\begin{equation}\label{s:bounds}
 \begin{aligned}
 \|(B,B_t,\nabla_y\pi_b)\|_{\rho_*}
      +\|(A,A_t,\pi_o)\|_{\rho_*,\gamma}&\le\mathcal P^C,\\
 \|(A-A_0,\pa_t(A-A_0),\pi_o-\pi_{o,0})\|_{\rho_*,\gamma}
     &\le\kappa\mathcal P^C .
 \end{aligned}
\end{equation}
In particular $z,z_t$ and any fixed number of their spatial
derivatives have unweighted norms at most $\mathcal P^C$ at
$\rho_*/2$, with the exponent allowed to depend on that fixed
number. The same bounds with an extra $\kappa$ hold for
$n\cdot z,n\cdot z_t$ by \eqref{s:split}.

Finally, in \eqref{s:ansatz} the leading velocity gradient is
$(F\pa_\theta A_0)\otimes m$. Multiply the primary equation
$\La A_0+n\pa_\theta\pi_{o,0}=0$ by $n^TK^{-1}$ and use
$n\cdot\pa_t A_0=0$ to obtain
\[
 \pa_\theta\pi_{o,0}
   =-2\alpha\chi\frac{m\cdot Mv}{|m|^2}f_\delta .
\]
The two angular differentiations of pressure therefore give
$(m\otimes m)\pa_\theta^2\pi_{o,0}$. Every other term in these
two physical derivatives contains either an explicit $\kappa$,
a difference in the second line of \eqref{s:bounds}, or a slow
derivative from $D$. Only derivatives of $\pi_b$ occur.
Sobolev embedding at a smaller radius bounds all such terms by
$C\kappa\mathcal P^C$ uniformly. We have proved the analogues of
\eqref{eq:grad} and \eqref{eq:hess} for $\bar u,\bar p$ with this
error. One can also check the sign of the pressure term by taking
the trace. If $D_0=\alpha\chi f_\delta' v\otimes m$, then $D_0^2=0$
because $v\cdot m=0$. The leading difference in the pressure
Poisson equations is therefore
\[
 -\tr\big((M+D_0)^2-M^2\big)
 =-2\alpha\chi f_\delta'\,m\cdot Mv,
\]
which is precisely the trace of the leading matrix in
\eqref{eq:hess}.

More generally split
$(\bar u-u,\nabla_x\bar p-\nabla_x p)=W_o+W_b$ at $x=X(t,\ell y)$
by
\[
 \begin{aligned}
 W_o(t,x)&=\lambda\big(F(A+\kappa C(A)),F^{-T}D\pi_o\big)
                              (t,y,kn\cdot y),\\
 W_b(t,x)&=\lambda\kappa\big(FB,F^{-T}\nabla_y\pi_b\big)(t,y).
 \end{aligned}
\]
For each fixed integer $d\ge0$,
\begin{equation}\label{s:physicalsplit}
 \begin{aligned}
 \|\nabla_x^d W_o(t)\|_\infty
 &\le\lambda^{1-d}\mathcal P^{C_d}\gamma(t),\\
 \|\nabla_x^d W_b(t)\|_\infty
 &\le\kappa^2\ell^{1-d}\mathcal P^{C_d},\\
 \operatorname{supp} W_o(t)&\subseteq X(t,\ell\operatorname{supp}\chi).
 \end{aligned}
\end{equation}
Indeed the transverse solve and \eqref{s:update} preserve the
support restriction at every step. Apply
$\lambda^{-1}F^{-T}D$ to $W_o$ retaining weight $\gamma$,
and $\ell^{-1}F^{-T}\nabla_y$ to $W_b$, using \eqref{s:bounds}
at a smaller radius. The same bounds in $L^2_x$ gain a factor
$C_d\ell^{3/2}$ by taking the angular supremum via $H^1(\T)$
and changing variables by the volume-preserving parent map.
The material derivative of the velocity increment along the parent
uses $F_t,z_t$ in the same spaces. Subtracting parent transport
gives all finite spatial Sobolev orders for $\pa_t\bar u$ at fixed
$k$.

\section{Correction in three particle labels}\label{sec:correction}

We prove Proposition~\ref{prop:packet} using the approximate fields of
Section~\ref{sec:sources}. Write $\bar Y$ for the particle map of $\bar u$.
For fixed parameters the approximate velocity is smooth with bounded
spatial derivatives, and $\bar Y$ is a volume-preserving diffeomorphism.
Our convention for the defect is
\[
 \bar Y_{tt}(t,a)=(-\nabla\bar p+\res)(t,\bar Y(t,a)).
\]
We shall use the pressure only through its gradient.

The natural spatial unit for comparing particles is the wavelength
$\lambda=\ell/k$. We rescale both the label and the position, putting
\begin{equation}\label{c:units}
 b=a/\lambda,\qquad
 \bar Z(t,b)=\lambda^{-1}\bar Y(t,\lambda b),\qquad
 J=D_b\bar Z,\qquad
 R_b=D_b\big[\lambda^{-1}\res(t,\bar Y(t,\lambda b))\big].
\end{equation}
Here $D_b$ is the ordinary Jacobian. The notation $R_b$ denotes the
whole matrix in \eqref{c:units}. In particular it includes the derivative
of the particle map. Since $\det J=1$, estimates for $J^{-1}$ follow by
taking cofactors. We first give the correction argument for prescribed
bounds on $J$ and $R_b$, and then verify those bounds.

\subsection{Finite derivative sums and reconstruction}

For an instantaneous field in the $b$ variables let
\[
 |f|_{r,p}^{[m]}=\sum_{j=0}^m \frac{r^j}{(j!)^2}
         \sum_{|I|=j}\|\pa^I f\|_{L^p},\qquad
 |f|_{r,p}=|f|_{r,p}^{[\infty]} .
\]
As before, $I$ is an ordered word and we sum the norms of components.
Within these sums and the reconstruction estimates, $m$ is an
integer cutoff, separate from the transported normal of
Proposition~\ref{prop:packet}.
Suppose, with $B_0\ge2$ and $0<r_0\le1$, that
\begin{equation}\label{c:mult}
 \sup_{0\le t\le S}|(J,J_t,J_{tt})|_{r_0,\infty}\le B_0 .
\end{equation}
For a numerical $c_0\in(0,1)$ to be fixed below and $m\ge4$, define
\begin{equation}\label{c:norms}
 r=c_0r_0 B_0^{-3},\qquad
 \mathcal X(f)=C_* r^{-2}|f|_{r,2}^{[m]},\qquad
 \mathcal Y(f)=|f|_{r,\infty}^{[m]}.
\end{equation}
We keep the cutoff finite until after the continuation argument.

\begin{lemma}\label{c:algebra}
For a numerical choice of $C_*$ the bounds
\[
 \mathcal X(fg)\le\mathcal Y(f)\mathcal X(g),\qquad
 \mathcal X(fg)\le\mathcal X(f)\mathcal X(g)
\]
hold uniformly in $0<r\le1$ and $m\ge4$. Moreover
$\|f\|_\infty+r\|D_b f\|_\infty\le C\mathcal X(f)$.
\end{lemma}

\begin{proof}
In the Leibniz formula of order $j$ there are $\binom jl$ choices
of the $l$ derivatives on the first factor. Dividing by the two
corresponding weights gives $\binom jl^{-1}$, proving the multiplier
estimate. For the other product bound put the factor of lower
derivative order, say $l\le j/2$, in $L^\infty$ by the embedding of
$H^2(\R^3)$. We have $l+2\le m$. If this embedding costs $d$ extra
derivatives, $0\le d\le2$, the ratio of weights including the binomial
coefficient is at most
\[
 \binom jl^{-1}r^{-d}
       \left(\frac{(l+d)!}{l!}\right)^2
 \le r^{-2}\frac{(l+2)^4}{\binom{2l}{l}}
 \le C r^{-2}.
\]
For fixed $d$, each pair of orders $l+d,j-l$ enters at most once
for the chosen assignment of factors. Summing and allowing the reverse
assignment proves the result upon increasing $C_*$. The last assertion
uses the same embedding at orders zero and one.
\end{proof}

For a matrix $Q$ set $\as Q=Q-Q^T$ and define $\ax([v]_\times)=v$
where $[v]_\times x=v\times x$. Introduce
\[
 \cD_J A=\tr(AJ^{-1}),\qquad
 \cC_J A=\ax\as(J^TA).
\]

\begin{lemma}\label{c:reconstruction}
For $A=D_b w$ with $w\in H^{m+1}(\R^3)$, a sufficiently small
numerical $c_0$ in \eqref{c:norms} gives
\begin{equation}\label{c:divcurl}
 \mathcal X(A)\le C\big(B_0\mathcal X(\cD_J A)
                       +B_0^2\mathcal X(\cC_J A)\big).
\end{equation}
\end{lemma}

\begin{proof}
In the variable $\zeta=\bar Z(t,b)$ the gradient of $w\circ\bar Z^{-1}$
pulls back to $AJ^{-1}$. For every $v$ the triple product identity
gives $J^T[v]_\times J=[J^{-1}v]_\times$ since $\det J=1$.
Apply this identity to $\as(AJ^{-1})$ to see that the divergence and
curl pull back to $\cD_J A$ and $J\cC_J A$, respectively. The
whole-space Fourier identity
\[
 \|\nabla W\|_2^2=\|\Div W\|_2^2+\|\curl W\|_2^2
\]
applies to $W=w\circ\bar Z^{-1}$ by volume preservation and the
bounds on $J^{-1}$. Multiplying the pulled-back gradient by $J$ on
the right gives the desired estimate at order zero. This step uses
the gradient hypothesis on $A$.

For each word $I$ use the order-zero estimate with $w$ replaced by
$\pa^I w$. In commuting the derivatives through $\cD_J$ and $\cC_J$,
every extra term has at least one derivative on $J^{-1}$ or $J$.
The cofactor formula gives $|J^{-1}|_{r_0,\infty}\le C B_0^2$.
The sum of the positive orders at $r$ is bounded by $r/r_0$ times
the sum at $r_0$. By the multiplier calculation in Lemma~\ref{c:algebra},
the two commutators together cost at most
$C B_0^3(r/r_0)\mathcal X(A)$. Choosing $c_0$ small absorbs them.
\end{proof}

\subsection{The exact solution with the same initial velocity}

Let $Y$ denote the particle map of the exact Euler solution $u_+$
with $u_+(0)=\bar u(0)$. For the moment work within its smooth
lifespan and on $[0,S]$. Set
\[
 Z(t,b)=\lambda^{-1}Y(t,\lambda b),\quad F_e=D_b Z,\quad
 E=F_e-J,\quad
 (X_0,V_0,W_0)=(\mathcal X(E),\mathcal X(E_t),\mathcal X(E_{tt})).
\]
Both $E(0)$ and $E_t(0)$ vanish. On each compact time interval
under consideration, the displacements of the two maps and their
first two time derivatives have all finite Sobolev orders for fixed
$\lambda$. At order zero this follows from volume preservation and
time integration of the velocity. For the acceleration one uses
the pressure gradient and, in the approximate equation, the defect.
At positive orders the differentiated trajectory equation first
bounds the derivatives in $L^\infty$ by induction. In each product
one may then estimate a spatial derivative of the Eulerian field
in $L^2$ by volume preservation and the other factors in $L^\infty$.
This justifies the use of Lemma~\ref{c:reconstruction} at every
finite cutoff.

Let $\eta$ bound $\sup_t\mathcal X(R_b)$ for all cutoffs.
For a sufficiently large numerical $C_0$ put
\[
 K_0=C_0 B_0^3,\qquad \Delta=\eta\exp(K_0 S).
\]
We claim that for $\Delta$ smaller than an absolute constant the
exact solution continues through $S$ and satisfies
\begin{equation}\label{c:bounds}
 X_0\le\Delta/K_0,\qquad V_0\le\Delta,\qquad
 W_0\le C B_0^3\Delta .
\end{equation}

Indeed the derivative of a pressure gradient, pulled back on both
sides by a deformation matrix, is symmetric. The two acceleration
equations therefore give
\[
 \as(F_e^T F_{e,tt})=0,\qquad
 \as(J^T J_{tt})=\as(J^T R_b).
\]
As in the Cauchy invariants for Euler flow \cite{ZF}, we integrate
once, using symmetry of $J_t^TJ_t$ and $F_{e,t}^TF_{e,t}$.
The initial skew parts agree. Subtracting also the first derivatives
of $\det F_e=\det J=1$ yields
\begin{align}
 \cD_J E_t&=\tr\big(F_{e,t}(J^{-1}-F_e^{-1})\big),\label{c:trace}\\
 \cC_J E_t&=-\ax\as(E^T F_{e,t})
            -\int_0^t\cC_{J(s)}R_b(s)\,\dd s .\label{c:curl}
\end{align}
In particular, a gradient added to the defect makes no contribution
to the integral in \eqref{c:curl}.

When $X_0\le1$, expanding the quadratic cofactors and applying
Lemma~\ref{c:algebra} gives
$\mathcal X(J^{-1}-F_e^{-1})\le C B_0 X_0$.
Write $F_{e,t}=J_t+E_t$. The right sides of
\eqref{c:trace} and \eqref{c:curl} in $\mathcal X$ are bounded by
$C(B_0+V_0)B_0 X_0$ and $C((B_0+V_0)X_0+tB_0\eta)$.
Equation~\eqref{c:divcurl} now gives
\[
 V_0\le C\big(B_0^3 X_0+B_0^2X_0 V_0+t B_0^3\eta\big).
\]
On the interval where $X_0\le c_1 B_0^{-2}$, with $c_1$ small,
this implies $V_0\le K_0(X_0+t\eta)$. Since
$X_0(t)\le\int_0^t V_0(s)\,\dd s$, scalar comparison gives
\[
 X_0(t)\le\frac{\eta}{K_0}\big(\ee^{K_0t}-1-K_0t\big),\qquad
 V_0(t)\le\eta(\ee^{K_0t}-1).
\]
The first bound is at most $\Delta/K_0$, strictly below
$c_1 B_0^{-2}$ for sufficiently small $\Delta$, independently of
$m$ and $B_0$. Continuity closes the estimate. Already $m=4$ gives
\[
 \|\nabla u_+(t)\|_\infty
   =\|F_{e,t}F_e^{-1}\|_\infty\le C B_0^3.
\]
The Sobolev energy inequality and local existence extend the
solution through $S$. The preceding argument then applies on
the whole interval for every $m$.

For the second derivative define
$Q(A,U)=-D^2\det(A)[U,U]$. Differentiating a determinant-one path
twice gives $\tr(A_{tt}A^{-1})=Q(A,A_t)$.
In dimension three the expression on the right is trilinear in
the three slots $A,A_t,A_t$. Consequently
\begin{align*}
 \cD_J E_{tt}
   &= Q(F_e,F_{e,t})-Q(J,J_t)
      +\tr\big(F_{e,tt}(J^{-1}-F_e^{-1})\big),\\
 \cC_J E_{tt}
   &=-\ax\as\big(E^T F_{e,tt}+J^T R_b\big).
\end{align*}
The difference of the $Q$ terms costs at most
$C B_0^2(X_0+V_0)$. Splitting $F_{e,tt}=J_{tt}+E_{tt}$
and using \eqref{c:divcurl} gives
\[
 W_0\le C\big(B_0^3(X_0+V_0+\eta)+B_0^2 X_0W_0\big).
\]
Decreasing $c_1$ if needed absorbs the last term. This proves
\eqref{c:bounds}. We may now pass to the full series by monotone
convergence at each time.

\subsection{Composition and restriction to the physical graph}

We verify \eqref{c:mult} and estimate $\eta$. In this subsection the
same derivative sums are also used in four variables on
$\R^3\times\T$. Write $D_4$ for the ordinary Jacobian in these
variables, reserving $D$ for the operator in Section~\ref{sec:sources}.

We record the composition rule explicitly. Let $v$ be the sum of
the positive orders of $|G|_{\rho,\infty}^{[m]}$, allowing $G$
to be unbounded at order zero. For $p=\infty$, or for $p=2$ when
$G$ preserves volume, we have
\begin{equation}\label{c:composition}
 |f\circ G|_{\rho,p}^{[m]}\le
   \sum_{q=0}^m\frac{v^q}{(q!)^2}
                 \sum_{|I|=q}\|\pa^I f\|_p .
\end{equation}
For the positive orders on the left one may start the right side
at $q=1$. To verify this, partition the $j$ differentiated slots
into $q$ nonempty blocks. When all ordered block lengths
$j_1,\ldots,j_q$ are summed, the coefficient is
$j!/(q!\prod_i j_i!)$. Ordered words in the input variables sum
independently on the individual blocks. Relative to the series
weights for the outer and inner functions the remaining factor is
\[
 \frac{q!\prod_i j_i!}{j!}\le1.
\]
Equality holds for singletons and growing any one block can only
decrease the ratio. For $p=2$ the outer derivative is estimated
in $L^2$ after the change of variables, with all inner derivatives
in $L^\infty$. For the angle coordinate we work with a lift and
take norms on a period. We also use that a fixed number of extra
derivatives can be estimated on half the original radius with
only a fixed power of its inverse, by shifting the factorial weights.

Define the linear map $L_0 w=(\kappa w,n\cdot w)$, reducing the last
coordinate modulo $2\pi$, and set $\mathcal V=L_0 z$ as a vector
field, without this reduction on vectors. Let $\Phi$ be the flow
of $\mathcal V$ on $\R^3\times\T$ and solve
\[
 \Psi_t(t,b)=z(t,L_0\Psi(t,b)),\qquad \Psi(0,b)=b.
\]
The two vector fields have divergence $D\cdot z=0$ in their
respective variables. Hence both flows preserve volume, and
uniqueness gives $L_0\Psi(t,b)=\Phi(t,L_0 b)$. We use the notation
$g^\sharp(t,b)=g(t,\Phi(t,L_0 b))$. By differentiating
$X(t,\lambda\Psi)$ and using the prescribed velocity increment
we obtain
\begin{equation}\label{c:flow}
 \bar Y(t,\lambda b)=X(t,\lambda\Psi(t,b)),\qquad
 J=F^\sharp D_b\Psi,\qquad
 \Psi=b+\int_0^t z^\sharp(s,b)\,\dd s .
\end{equation}
Here $F(t,y)$ is extended constantly in the angle and
$\ell\kappa\Psi=\lambda\Psi$.

By the profile estimates \eqref{s:bounds}, after
discarding the time weight using its upper bound and shrinking
the radius a fixed number of times, the instantaneous $L^2$ and
$L^\infty$ series of $z,z_t$ and their first two spatial
derivatives are bounded by $\mathcal P^C$ at a radius
$\mathcal P^{-C}$. Since $n\cdot A=n\cdot A_t=0$, the corresponding
bounds for $\mathcal V,\mathcal V_t$ have the additional factor
$\kappa$. For the positive sum $v(t)$ of $\Phi$ at radius $\rho$,
\eqref{c:composition} and the flow equation imply
\[
 v(t)\le C\rho+\int_0^t\kappa\mathcal P^C v(s)\,\dd s
\]
as long as $v$ stays below the available radius for $D_4\mathcal V$.
Indeed the positive outer sum is bounded by $v$ times the series
of $D_4\mathcal V$ at that radius. Taking $\rho$ a sufficiently
small fixed fraction of the radius closes the estimate at every
cutoff, since $\kappa\mathcal P^C\le1$ under the frequency hypothesis
with $Q$ large. The variational equation
$(D_4\Phi)_t=((D_4\mathcal V)\circ\Phi)D_4\Phi$
then gives $|D_4\Phi|_{\rho,\infty}\le C$ by the product bound
and Gronwall's inequality.

The last substitution, from four variables to three, obeys
\begin{equation}\label{c:graph}
 \|f(L_0b)\|_{L^2_b}
   \le C k^{3/2}\|f\|_{L_y^2 H_\theta^1}.
\end{equation}
Indeed take the supremum in the angle by one-dimensional Sobolev
embedding, then change variables to $y=\kappa b$.

The factor $k^{3/2}$ is needed even for a differentiated oscillation.
Take $n=(1,0,0)$ and $f(y,\theta)=\exp(-|y|^2/2)\sin\theta$.
The derivative on the graph is
$\exp(-\kappa^2|b|^2/2)(\cos b_1-\kappa^2 b_1\sin b_1)$.
After the change of variables above, expand its square and use
$\int_\R\ee^{-z^2}\cos(2kz)\,\dd z=\sqrt\pi\,\ee^{-k^2}$
and its first two $k$ derivatives. This gives
\[
 \|\pa_{b_1}[f(\kappa b,b_1)]\|_2^2
 = k^3\pi^{3/2}\left(\frac12+\frac{1-\ee^{-k^2}}{4k^2}\right).
\]
We therefore keep this loss in the forcing estimate and use
supremum norms for the coefficients in the growth exponent.

Each further
$b$ derivative uses only the bounded matrix $L_0$. In the sums
this costs a fixed reduction of radius. Thus if $g$ has
$L^2$ series at most $A$ at a radius $\mathcal P^{-C}$, then
at a possibly smaller radius of the same form,
\begin{equation}\label{c:restriction}
 |g^\sharp|_{r_0,2}+|D_b g^\sharp|_{r_0,2}
      \le k^{3/2}\mathcal P^C A .
\end{equation}
To see this, first compose with $\Phi$ by
\eqref{c:composition} at a suitable radius. Spend two derivatives
on this four-dimensional series before \eqref{c:graph}, one for
the outer $b$ differentiation and one for the angle. For the
$L^\infty$ version of \eqref{c:restriction} the factor $k^{3/2}$
is absent. In particular, from \eqref{s:defect} applied to
$h=F^{-T}\mathcal E$ we find
\begin{equation}\label{c:force}
 R_b=D_b h^\sharp,\qquad
 |R_b|_{r_0,2}\le k^{3/2}\mathcal P^C\epsilon,\qquad
 |h^\sharp|_{r_0,\infty}\le\mathcal P^C\epsilon .
\end{equation}
Here the last bound follows by first using Sobolev embedding on
the product space. The factor $\lambda$ in $\res$ cancels exactly
against the scaling in \eqref{c:units}.

For clarity we expand the multipliers through two time derivatives.
Let $\mathfrak D=\pa_t+\mathcal V\cdot\nabla_{y,\theta}$,
$G_i=\mathfrak D^i F$ for $0\le i\le2$, and $L_b=D_b\Psi$.
Time differentiation of a sharp superscript applies $\mathfrak D$
before restriction. Thus
\begin{align*}
 L_b-I&=\int_0^t D_b z^\sharp(s,b)\,\dd s,\qquad
 (L_b)_t=D_b z^\sharp,\qquad
 (L_b)_{tt}=D_b(\mathfrak D z)^\sharp,\\
 J_t&=G_1^\sharp L_b+F^\sharp (L_b)_t,\\
 J_{tt}&=G_2^\sharp L_b+2G_1^\sharp (L_b)_t+F^\sharp (L_b)_{tt}.
\end{align*}
In particular $D_b z^\sharp=((D_4 z)\circ\Phi)(t,L_0 b)
(D_4\Phi)(t,L_0 b)L_0$. The formulas use only $z_t$ and spatial
derivatives, with no division by $\kappa$. By \eqref{eq:parent}
the $L^2$ series of $F-I,F_t,F_{tt}$ in $y$ cost at most
$\ell^{-3/2}\mathcal P^C$, since a $y$ derivative brings the
factor $\ell$. This bound is polynomial. The $L^\infty$ series
follow from the same hypothesis by embedding. Expanding
$\mathfrak D$ now shows that
\[
 G_0-I,\quad G_1,\quad G_2,\quad z,\quad\mathfrak D z
\]
have both types of series bounded by $\mathcal P^C$. In each
term of $J-I=(F^\sharp-I)+F^\sharp(L_b-I)$ and the two differentiated
identities we may estimate one such factor, or its differentiated
restriction, in $L^2$ and the others in $L^\infty$. We have proved
\begin{equation}\label{c:Jseries}
 B_0+r_0^{-1}\le\mathcal P^C,\qquad
 |(J-I,J_t,J_{tt})|_{r_0,2}\le k^{3/2}\mathcal P^C
\end{equation}
for a common choice in \eqref{c:mult} and \eqref{c:force}.
Only one factor $k^{3/2}$ occurs in each product.

\subsection{Comparison at a common spatial point}

We can take $\eta=k^{3/2}\mathcal P^C\epsilon$ in the correction
argument, increasing the fixed exponent to cover $C_*r^{-2}$.
Equations~\eqref{s:defect} and \eqref{c:Jseries} give
\[
 \log\Delta\le -cN_*\log k+\tfrac32\log k
                    +C\log\mathcal P+C\mathcal P^{C'}S .
\]
Choose the exponent $Q$ of Proposition~\ref{prop:packet} large
enough that the finitely many fixed polynomial factors needed here,
including $B_0^3$ and $r^{-1}$, are bounded by $C k^{1/1024}$.
Since $N_*=\lfloor k^{1/128}\rfloor$, increasing $k_0$ then gives
\begin{equation}\label{c:small}
 \Delta\le \exp\big(-cN_*\log k/2\big).
\end{equation}
In particular \eqref{c:bounds} holds through $S$.

We give the comparison for every fixed integer $d\ge0$. Uniformly
on $[0,S]$ it reads
\begin{equation}\label{c:smoothdiff}
 \|\nabla_x^d(u_+-\bar u)\|_\infty+
 \|\nabla_x^d(\nabla p_+-\nabla\bar p)\|_\infty
       \le \lambda^{1-d}\mathcal P^{C_d}\Delta .
\end{equation}
First, for $w\in L^2(\R^3)$ with $D_b w\in H^2$, Fourier inversion
and Cauchy--Schwarz give
\[
 \|w\|_\infty\le C\|D_b w\|_{H^2},\qquad
 |\xi|^{-1}(1+|\xi|^2)^{-1}\in L^2(\R^3).
\]
Applying this to $Z-\bar Z$ and its first two time derivatives and
using \eqref{c:bounds} gives
\begin{equation}\label{c:position}
 \|Z-\bar Z\|_\infty+\|Z_t-\bar Z_t\|_\infty+
     \|Z_{tt}-\bar Z_{tt}\|_\infty\le C B_0^3\Delta.
\end{equation}
All fixed positive orders in $b$ of these differences cost
$\mathcal P^{C_d}\Delta$ by the full series and embedding.

In the spatial variable $\zeta=x/\lambda$, divide each velocity
and pressure gradient by $\lambda$. At $\zeta=Z(t,b)$ their exact
values are $Z_t,-Z_{tt}$. At $\zeta=\bar Z(t,b)$ the approximate
values are $\bar Z_t,-\bar Z_{tt}+h^\sharp$. Thus the paired
differences and their fixed $b$ derivatives obey the preceding
bounds by \eqref{c:force}. Every positive $b$ derivative of the
approximate values costs at most $\mathcal P^{C_d}$ by
\eqref{c:mult} and \eqref{c:force}. To differentiate a pulled-back component $f$ in
$\zeta$, apply $(D_b f)F_e^{-1}$ for the exact flow and
$(D_b f)J^{-1}$ for the approximate flow. For every fixed order
the inverse matrices have $L^\infty$ derivative bounds
$\mathcal P^{C_d}$ and their difference has the extra factor
$\Delta$, by the cofactor formulas. Iterating the product rule,
each difference at order $d$ contains either a differentiated
difference of the paired values or a difference of inverse
matrices. The other factors are bounded by $\mathcal P^{C_d}$.
This proves the paired estimate for all $\zeta$ derivatives.
The approximate derivative of order $d+1$ is likewise bounded by
$\mathcal P^{C_d}$, giving the cost of moving from $\bar Z$ to
$Z$ by \eqref{c:position}. Since $Z$ is onto, returning to $x$
proves \eqref{c:smoothdiff}.

For $d=1$ this transfers the leading gradient and pressure Hessian
of Section~\ref{sec:sources} to the exact solution, proving
\eqref{eq:grad} and \eqref{eq:hess}. Only this fixed order enters
the frequency threshold. Also $\|\Psi-\id\|_\infty\le\mathcal P^C$
by \eqref{c:flow}, and $\|D_a X\|_\infty\le\mathcal P^C$ by
\eqref{eq:parent}. Thus at a common initial label,
\[
 |Y(t,\lambda b)-X(t,\lambda b)|
 \le \lambda\|Z-\bar Z\|_\infty
      +\lambda\|D_a X\|_\infty\|\Psi-\id\|_\infty
 \le\lambda\mathcal P^C .
\]
The approximate velocity increment $\lambda Fz$ has the same
bound. Together with \eqref{c:smoothdiff} at $d=0$ this proves
\eqref{eq:mapdiff}.

There is a useful consequence away from the oscillatory support.
At $x=X(t,\ell y)$ with $|y|>1/2$ the approximate velocity
increment and pressure gradient increment are precisely
\[
 \ell\kappa^2 F B,\qquad
 \ell\kappa^2 F^{-T}\nabla_y\pi_b .
\]
Indeed the transverse field and the oscillatory pressure vanish
on this open set, together with all their spatial derivatives.
Only the slow differentiation $\ell^{-1}F^{-T}\nabla_y$ acts
on the two displayed fields, component by component. By
\eqref{eq:parent} and \eqref{s:bounds} every fixed number of
derivatives of their factors in $y$ costs at most
$\mathcal P^{C_d}$. Consequently on this set the exact increments
satisfy
\begin{equation}\label{c:exterior}
 \begin{aligned}
 &|\nabla_x^d(u_+-u)(t,x)|
      +|\nabla_x^d(\nabla p_+-\nabla p)(t,x)|\\
 &\hspace{2em}\le
  \mathcal P^{C_d}\big(\ell^{1-d}k^{-2}+\lambda^{1-d}\Delta\big).
 \end{aligned}
\end{equation}
The first term comes from the mean field and the second from
\eqref{c:smoothdiff}. The derivative order in this estimate may
be fixed after the parameters of the packet have been chosen.

\subsection{Initial data and the all-order bound for the child}

At $t=0$ the particle map of the parent is the identity. The
two parts of the initial increment at $a=\ell y$ are therefore
\[
 \lambda(A+\kappa C(A))(0,y,kn\cdot y),\qquad
 \ell\kappa^2 B(0,y).
\]
The first is supported in $|a|\le\ell/2$ by the transverse solve.
The second is supported in $|a|\le2$ since $B(0)=L A_c b(0)$
in the notation of the mean equation. It vanishes for $L=0$.
For the first term use $\gamma(0)=\alpha$ and bound the angular
supremum by $H^1_\theta$ after taking $d$ derivatives. Each
physical derivative costs at most $C k/\ell$ times one derivative
of a profile. The additional derivative in $C(A)$ is available
at a fixed smaller radius. The second term costs only $\ell^{-1}$
per derivative. The $L^2$ volume factor is $\ell^{3/2}$ in both
cases. These facts and the bounds of Section~\ref{sec:sources}
give \eqref{eq:data} with a separate exponent for each $d$.

Under $(y,\theta)\mapsto(-y,-\theta)$, $F$ and $K$ are even
and the primary oscillation is odd. The angular primitive and
the spatial derivative in $C(A)$ each reverse parity. The two
curls in $T$ preserve parity together, as do their adjoints.
With odd velocities the gradient of each even pressure is odd,
and the quadratic terms in the momentum equation are odd.
Uniqueness of the two linear solves therefore preserves these
parities at every iterate, starting from zero sources. In
particular the approximate initial velocity is odd. Uniqueness
for Euler gives the same symmetry for $u_+$.

Finally, \eqref{c:Jseries} and \eqref{c:bounds} imply
\[
 \sup_t |(F_e-I,F_{e,t},F_{e,tt})|_{r,2}
       \le k^{3/2}\mathcal P^C,\qquad r^{-1}\le\mathcal P^C.
\]
To put the time supremum inside the word sum, use this bound
for each word separately and reduce the radius from $r$ to
$r/8$. The resulting geometric series has ratio $3/8$.
For an order $d\ge1$ in $a$, a derivative of $Y-\id$ is a
derivative of order $d-1$ of $F_e-I$ in $b$, multiplied by
$\lambda^{1-d}$. Its $L^2_a$ norm has the additional factor
$\lambda^{3/2}$. The same relation holds for the first two
time derivatives.

For the missing order zero, conservation of energy and volume
preservation give
\[
 \|Y_t\|_2=\|u_+(0)\|_2,\qquad
 \|Y-\id\|_2\le S\|u_+(0)\|_2,\qquad
 \|Y_{tt}\|_2\le\|u_+(0)\|_2\|\nabla u_+\|_\infty .
\]
The last inequality uses the $L^2$ orthogonal projection of the
transport term onto gradients. The initial energy norm costs
$\mathcal P^C$ by \eqref{eq:parent} and \eqref{eq:data} at $d=0$.
Combining these estimates, a bound for the left side of
\eqref{eq:parent} for the child at word length $j$ is
\[
 C^{j+1} k^{3/2}\mathcal P^C
       (k\mathcal P^C)^{j+6}((j+6)!)^2.
\]
Only fixed exponents occur here. Increase $Q$ so that
$\mathcal P^C\le k$ for these exponents and use
$((j+6)!/j!)^2\le C_6^{j+1}$. Increasing $k_0$ absorbs the
remaining geometric constants, giving
$k^{100(j+1)}(j!)^2$ simultaneously for all $j$. The output
exponent is independent of the input exponent. This completes
the proof of Proposition~\ref{prop:packet}.

\section{Amplification and transfer along a shifted ray}\label{sec:rays}
\subsection{The data passed from one stage to the next}

Let $N$ run over the sequence $N_0,N_0^2,N_0^4,\ldots$, with $N_0$
sufficiently large. We use positive parameters specified by
\begin{equation}\label{eq:scales}
\begin{array}{c|ccccccc}
 \text{parameter}&G&h_*&\kt&h_+&\ell^{-1}&\delta^{-1}&k\\ \hline
 \text{logarithm}&N^{1/8}&N^{1/4}&N^{3/8}&N^{1/2}&N^{5/8}&N^{5/8}&N^{3/4}
\end{array}
\end{equation}
The incoming shear has size $h_*$ and the new target shear has size
$h_+$. The frequency of the incoming wave is $\kt$, and $G$
controls the shear preceding it. Replacing $N$ by $N^2$ sends
$(G,h_*,\kt)$ to $(h_*,h_+,k)$. Define $L_N=4N^3/\sqrt{h_*}$.
This time length is distinct from the boundary penalty $L$.

Suppose the exact parent exists on $[0,t_0+2L_N]\subset[0,1]$
and satisfies \eqref{eq:parent} there with base $\kt^{100}$ in place
of $\mathcal P^{d_0}$. The first activation has $N=N_0,t_0=0$.
At every subsequent activation $t_0\ge L_{N_0}/8$ and $N\ge N_0^2$.
Assume on the whole parent interval
\[
 \|M\|_\infty\le C_M h_*,\qquad
 \|H\|_\infty\le C_H h_*G .
\]
For $t_0\le t\le t_0+2L_N$ assume that at the fixed central particle
\begin{equation}\label{eq:frame}
 \begin{aligned}
 M(t,0)&=B(t)+h(t)q(t)p(t)^T+E_c(t),\\
 h(t_0)&=h_*,\qquad |E_c(t)|\le C_E\kt^{-1/4},\\
 |B(t)|&\le C_M G,\qquad |\dot B(t)|\le C_B G^2 .
 \end{aligned}
\end{equation}
The mean field denoted by $B$ in Section~\ref{sec:sources} will no
longer be used. Here $B$ is the central gradient of the older flow,
the parent of
the current parent. In this section $p,q$ denote moving unit vectors
and $\nu=p\times q$, so $(p,q,\nu)$ is an oriented orthonormal
frame. The gradient of the older flow governs it by
\begin{equation}\label{eq:normalized}
 \begin{aligned}
 \dot p&=-B^Tp+(p\cdot Bp)p,\\
 \dot q&=-Bq+2p(p\cdot Bq)+(q\cdot Bq)q,\\
 \dot h/h&=-p\cdot Bp-q\cdot Bq .
 \end{aligned}
\end{equation}
These equations result from normalizing the normal and velocity in
\eqref{eq:ray} and taking the logarithmic derivative of the product
of their lengths. At activation suppose that the scalar couplings
satisfy
\begin{equation}\label{eq:coupling}
 a=p\cdot Bq,\qquad \beta=\frac{\nu\cdot Bq}{a},\qquad
 \tfrac12\le a\le2,\qquad \tfrac12\le\beta N^2\le2 .
\end{equation}
The letter $a$ in the ray estimates denotes this fixed scalar.
A subscript $a$ on a spatial derivative still refers to the
original particle label. Use the variables and times
\begin{equation}\label{eq:times}
 \begin{aligned}
 \varepsilon&=\sqrt{a/h_*},\qquad
 \tau=a(t-t_0)/\varepsilon,\qquad x=\sqrt\beta\,\tau,\\
 t_1&=t_0+\frac{N^2}{\sqrt{\beta a h_*}},\qquad
 S=t_1+2L_{N^2}.
 \end{aligned}
\end{equation}
Thus $x(t_1)=N^2$ and $L_N/8\le t_1-t_0\le L_N/2$. Since
$L_{N^2}/L_N=N^3\exp((N^{1/4}-N^{1/2})/2)$ decays faster
than any negative power of $N$, $S<t_0+2L_N$ for large $N_0$.
The next activation is at $t_1$.

\subsection{The ray estimates}

The stationary problem prescribes a displacement at activation. Its
terminal velocity must excite a growing solution of the forward
equation. We first choose the displacement, then estimate the forward
solution relative to its growth. We use a single frame along the
central particle for all labels in the packet.

Fix $0\le c\le1$ throughout the construction. On $[t_0,S]$ put
\begin{equation}\label{g:idealray}
 Y=x-\sqrt N,\qquad P=Y^2-c,\qquad Q=-2\sqrt\beta\,Y,\qquad D=1+P^2 .
\end{equation}
Here $P$ is a component of the model normal and $D$ is a scalar
denominator, distinct from the differential operator of
Section~\ref{sec:sources}. The variable $Y$ is a shifted coordinate
along a ray, distinct from the particle map of
Section~\ref{sec:correction}. We reserve
$\mathcal P$ for the budget in Proposition~\ref{prop:packet}. Define
\begin{equation}\label{g:clock}
 s(t)=\frac1{\sqrt\beta}\int_{-\sqrt N}^{Y(t)}
       \frac{\dd z}{\sqrt{1+(z^2-c)^2}},
 \qquad s_1=s(t_1),\qquad g(t)=\exp(\sqrt2\,s(t)).
\end{equation}
The clock $s$ runs fastest near $P=0$. For $c>0$ the ray crosses
this set twice. All estimates below are uniform up to $c=0$.

\begin{proposition}\label{prop:rays}
Assume the stage hypotheses above, including \eqref{eq:coerc} on
$[0,S]$. For sufficiently large $N_0$ one can choose a unit normal
$n$ and constant data for \eqref{eq:ray} as in
Proposition~\ref{prop:packet}. For $t_0>0$ these data satisfy
$|\xi_T|\le (N\kt)^C$. For $t_0=0$ the initial velocity has unit
length. On $|y|\le 1/2$ the forward propagator $\mathcal U_R$ in the
coordinates $R^TF^{-1}v$ satisfies
\[
 \|\mathcal U_R(t,t',y)\|
 \le (N\kt/\varepsilon)^C\,g(t)/g(t')
 \qquad (t_0\le t'\le t\le S).
\]
For some absolute $\gamma_0>0$ the central gain and the required
amplitude satisfy
\begin{equation}\label{g:gain}
 \begin{aligned}
 A_*&=|m(t_1,0)|\,|v(t_1,0)|\ge \ee^{\gamma_0N},\\
 \alpha&=\delta h_+/A_*\le \ee^{-\gamma_0N},
 &\sup_{t_0\le t\le S}\alpha g(t)&\le (N\kt)^C .
 \end{aligned}
\end{equation}
Uniformly on $|y|\le1/2$ one has
\begin{equation}\label{g:ratio}
 \begin{aligned}
 |m|\,|v|&\le 10 A_* &&(0\le t\le S),\\
 |m|\,|v|&\le \ee^{-\gamma_0N}A_* &&(0\le t\le t_0),\\
 m\cdot Mv&>0 &&(t_0\le t\le S,\ Y\ge\sqrt c).
 \end{aligned}
\end{equation}
On $[t_0,t_1]$ the following bounds hold with an absolute $c_0'>0$,
also uniformly on the packet support.
\begin{equation}\label{g:handoff}
 \begin{aligned}
 |m|\,|v|&\le \ee^{-\gamma_0N}A_* &&(Y\le 2),\\
 \nu(t)\cdot(m\times v)&\ge 0 &&(Y\ge 2),\\
 \nu(t)\cdot(m\times v)&\ge c_0'A_* &&(Y\ge N^2/2).
 \end{aligned}
\end{equation}
At $(t_1,0)$ define $p_+=m/|m|$, $q_+=v/|v|$,
$\nu_+=p_+\times q_+$ and use the parent gradient $M$ to set
\[
 a_+=p_+\cdot Mq_+,\qquad
 \beta_+=\nu_+\cdot Mq_+/a_+ .
\]
Then $a_+>0$, and
\begin{equation}\label{g:transfer}
 \frac{a_+}{a}=1+O(N^{-6}),\qquad
 \beta_+N^4=1+O(N^{-3/2}).
\end{equation}
The leading term in \eqref{eq:grad} at this point is
$h_+q_+p_+^T$.
\end{proposition}

The rest of this section proves Proposition~\ref{prop:rays}. The
constants in intermediate error estimates may depend on the fixed
constants in the stage hypotheses. We write $\fr$ for a scalar, vector
or matrix bounded in norm by $C_j N^{-j}$ for every fixed $j\ge0$,
uniformly on the indicated time and label sets. Each occurrence can
denote a different error. Fixed polynomial factors in $N$ preserve
this convention. We keep larger factors explicit until they have
been estimated.

\subsection{Choosing the endpoint in the moving plane}

In this subsection $p,q,\nu$ without a time argument denote the
frame at $t_0$. Write
\[
 \begin{gathered}
 d_*=N-c,\qquad Q_*=2\sqrt{\beta N},\qquad l_*=\varepsilon Q_*,
 \qquad R_*=\sqrt{1+d_*^2},\qquad w_*=\sqrt{1+l_*^2/R_*^2},\\
 m_*=d_*p+l_*q+\nu,\qquad
 s_0=|F(t_0,0)^Tm_*|^{-1},\qquad n=s_0 F(t_0,0)^Tm_* .
 \end{gathered}
\]
Thus $m(t_0,0)=s_0m_*$. The bound \eqref{eq:parent} and the
cofactor formula give $s_0^{\pm1}\le (N\kt)^C$. The two vectors
\[
 e=\frac{p-d_*\nu}{R_*},\qquad
 f=\frac{q-l_*(d_*p+\nu)/R_*^2}{w_*}
\]
form an orthonormal basis of $m_*^\perp$. The identities
$q\cdot e=0$ and $q\cdot f=1/w_*$ will fix the normalization.

Suppose first that $t_0>0$. Along the central particle let
$\Pi(t)$ denote orthogonal projection onto
$m(t,0)^\perp=F(t,0)n^\perp$. For $d\in m_*^\perp$ let $\eta_d$
be the stationary path from zero to $d$ in these planes, and put
$\Lambda d=\Pi(t_0)\dot\eta_d(t_0)$. To see that this defines a
linear map, one may take terminal coordinates $R^TF(t_0,0)^{-1}d$
in the linear problem of Section~\ref{sec:sources}. For a second
displacement $\widetilde d$, integration by parts gives
\[
 \int_0^{t_0}\big(\dot\eta_d\cdot\dot\eta_{\widetilde d}
        -H\eta_d\cdot\eta_{\widetilde d}\big)\,\dd t
    =\Lambda d\cdot\widetilde d .
\]
Indeed $\ddot\eta_d+H\eta_d$ is orthogonal to the moving plane
by stationarity against compactly supported variations. This
identity proves symmetry. Every path starting at zero obeys
$\int|\eta|^2\le(t_0^2/2)\int|\dot\eta|^2$. Hence
\eqref{eq:coerc} implies that the action is nonnegative and the
stationary path minimizes it at fixed endpoints.

For the upper bound take the competitor $\rho(t)\Pi(t)d$, where
$\rho$ vanishes up to $t_0-h_*^{-1}$ and then increases linearly
to one. This interval fits since $t_0\ge L_{N_0}/8$ and $N\ge N_0^2$.
Differentiating the unit normal in \eqref{eq:ray} gives
$\|\dot\Pi\|\le C\|M\|\le C h_*$. The kinetic integral is at most
$C h_*|d|^2$ and the absolute pressure integral is at most
$C h_*G h_*^{-1}|d|^2$. We have proved
\begin{equation}\label{g:Lambda}
 0\le\Lambda=\Lambda^T\le C h_* I .
\end{equation}

Since $\dot\eta=M\eta+v$ and $v(t_0,0)\in m_*^\perp$, the velocity
associated with $d$ is $(\Lambda-M_\perp)d$, where $M_\perp$ is the
orthogonal compression of $M(t_0,0)$ to $m_*^\perp$. In the basis
$e,f$, write
\[
 \Lambda=\begin{pmatrix}A&D_0'\\D_0'&C'\end{pmatrix},
 \qquad
 M_\perp=\begin{pmatrix}0&0\\H_0&-D_0\end{pmatrix}+O(G+1),
 \qquad
 H_0=\frac{h_*}{R_*w_*},\quad
 D_0=\frac{h_*l_*d_*}{R_*^2w_*^2}.
\]
The explicit matrix is the compression of $h_*qp^T$.
Take $d=-e+\vartheta f$ with $\vartheta=0$ if $D_0'\le H_0/2$
and $\vartheta=A/D_0'$ otherwise. By \eqref{g:Lambda} we have
$0\le\vartheta\le C R_*$. Before the error $O((G+1)R_*)$ the two
components of velocity satisfy
\[
 -A+D_0'\vartheta\le0,\qquad
 H_0-D_0'+(C'+D_0)\vartheta\ge H_0/2 .
\]
For the second choice of $\vartheta$ this uses
$AC'\ge(D_0')^2$ and $D_0\ge0$. The error is $o(H_0)$ by
\eqref{eq:scales}. Thus the $q$ component of the velocity is at
least $H_0/(4w_*)$. Divide both $d$ and its velocity by that
component, and denote the normalized displacement by $d_{\rm n}$.
For the resulting central velocity,
\begin{equation}\label{g:endpoint}
 v\cdot q=1,\qquad v_e=v\cdot e\le C(G+1)R_*^2/h_*,
 \qquad |v_e|\le C R_*^2 .
\end{equation}
The last bound follows from the operator norms of $\Lambda$ and
$M_\perp$. Large negative values of $v_e$ are allowed.
Take the same $\xi_T=R^TF(t_0,0)^{-1}d_{\rm n}$ at every label.
Since $F(t_0,0)^{-1}d_{\rm n}\in n^\perp$, this produces the
specified displacement at the center. Moreover
$|d_{\rm n}|\le C R_*^2/h_*$ and $|\xi_T|\le(N\kt)^C$.

When $t_0=0$, take the unit vector in the direction
\begin{equation}\label{g:zero}
 \varepsilon U_0p+q+\varepsilon W_{30}\nu,\qquad
 U_0=-\frac{d_*Q_*}{2R_*^2},\qquad W_{30}=-d_*U_0-Q_*.
\end{equation}
It belongs to $m_*^\perp=n^\perp$ and its normalized $q$ component
is at least $1/2$.

\subsection{The scaled equations in the rotating frame}

We first control variation across the support. The parent estimate
\eqref{eq:parent}, applied in the original labels, implies
\[
 \sup_{|y|\le1/2}|M(t,y)-M(t,0)|\le C\ell\kt^C .
\]
At $t_0$ the corresponding differences for $m,v$ are at most
$\ell(N\kt)^C$. For $m$ this follows from $F^{-T}$, and for $v$
from the uncut history estimate \eqref{s:history} and
\eqref{g:endpoint} when $t_0>0$. Here $t_0^{-1}\le\kt^C$.
When $t_0=0$ these differences vanish. For each fixed $C$,
\begin{equation}\label{g:small}
 \ell(N\kt/\varepsilon)^C\le\exp(-N^{5/8}/2)
\end{equation}
once $N$ is large, by \eqref{eq:scales}. This controls all changes
of coordinates in the initial errors.

Let $\RR=(p,q,\nu)$ and $S_f=\RR^T\dot{\mathcal R}_f$. In the moving frame
we use $M,B$ for their conjugates by $\RR$ and subscripts such as
$B_{pq}=p\cdot Bq$ for the entries. The three independent entries
of the skew matrix $S_f$ are
\[
 (S_f)_{12}=B_{pq},\qquad (S_f)_{13}=B_{p\nu},\qquad
 (S_f)_{32}=-B_{\nu q}.
\]
Differentiating $\RR^Tm$ and $\RR^Tv$ in \eqref{eq:ray} gives the
linear terms $-(M-S_f)^Tm$ and $-(M+S_f)v$, respectively. The
scalar in the projection term is still $m\cdot Mv$.
By \eqref{eq:times}, $0\le\tau\le C N^3$ on the forward interval.
Since $\|\dot{\mathcal R}_f\|\le CG$, differentiation of a moving entry
of $B$ costs $O(G^2)$. Consequently
\begin{equation}\label{g:variation}
 h/h_*=1+O(\varepsilon N^3G),\qquad
 B_{ij}(t)-B_{ij}(t_0)=O(\varepsilon N^3G^2).
\end{equation}
Both errors are $\fr$.

In the frame write $m/s_0=(P_a,\varepsilon Q_a,N_a)$ and use
primes for $\tau$ derivatives. With $L_m=\operatorname{diag}
(1,\varepsilon,1)$, the normal generator in these variables is
$-(\varepsilon/a)L_m^{-1}(M-S_f)^TL_m$. The shear contributes
$-\varepsilon^2 h/a$ in position $(1,2)$. The only entries of
the older matrix without a small factor come from
$(B-S_f)_{12}=0$ and $(B-S_f)_{32}=2B_{\nu q}$.
The central remainder in \eqref{eq:frame} and the variation across
labels occur with bounded factors. Using \eqref{g:variation}, we get
\[
 \frac{\dd}{\dd\tau}\begin{pmatrix}P_a\\ Q_a\\ N_a\end{pmatrix}
 =
 \left[\begin{pmatrix}0&-1&0\\0&0&-2\beta\\0&0&0\end{pmatrix}
       +\fr\right]\begin{pmatrix}P_a\\ Q_a\\ N_a\end{pmatrix}.
\]
The constant matrix has cube zero. Its propagator has polynomial
norm on this whole interval. In variation of constants the integral
of the error is therefore bounded by $N^C|\fr|$ times the supremum
of the solution and can be absorbed. Using the central initial
triple $(d_*,Q_*,1)$ and \eqref{g:small} gives
\begin{equation}\label{g:normal}
 (P_a,Q_a,N_a)=(P,Q,1)+\fr,\qquad N_a\ge1/2 .
\end{equation}

Write $v=(\varepsilon U,V,\varepsilon W_3)$ in frame coordinates.
Orthogonality implies $W_3=-(P_aU+Q_aV)/N_a$. Using
$\varepsilon^2h_*/a=1$, we obtain
\begin{equation}\label{g:pressure}
 \frac{m\cdot Mv}{s_0 a}
   =(P+\beta)V+QU+\fr\,(|U|+|V|).
\end{equation}
The three leading contributions are from $B_{pq}$, $B_{\nu q}$
and the shear, in that order. All other entries of $B$ carry at
least one factor $\varepsilon$ and at most a polynomial in $N$
from \eqref{g:normal}. In the $U$ equation the entry
$(B+S_f)_{12}=2B_{pq}$ contributes $-2V$ to leading order.
In the $V$ equation the shear contributes $-U$, and the projection
term has a factor $\varepsilon^2 Q_a$. Thus the generator for
$(V,U)$ differs by a matrix $\fr$ from the generator of
\begin{equation}\label{g:system}
 V_i'=-U_i,\qquad
 U_i'=-2V_i+\frac{2P}{D}\big((P+\beta)V_i+QU_i\big).
\end{equation}
The error bound is an operator estimate, valid for every vector
in the transverse plane.

\subsection{A positive potential and the initial slope}

Since $P'=-Q$, eliminating $U_i$ in \eqref{g:system} gives
$(DV_i')'=2(1-\beta P)V_i$. The right hand coefficient changes
sign as the ray advances. Use the time $s$ in \eqref{g:clock},
so that $\dd s/\dd\tau=D^{-1/2}$, and set $W=D^{1/4}V_i$. Then
\[
 \binom{W}{W_s}=T\binom{V_i}{U_i},\qquad
 T=\begin{pmatrix}D^{1/4}&0\\D'/(4D^{1/4})&-D^{3/4}\end{pmatrix}.
\]
Differentiation, followed by substitution of $P''=2\beta$ and
$(P')^2=4\beta Y^2$, gives the exact equation
\begin{equation}\label{g:potential}
 \begin{aligned}
 W_{ss}
 &=\left(2(1-\beta P)+\frac{D''}{4}
                          -\frac{(D')^2}{16D}\right)W\\
 &=\left(2+\beta c+\frac{\beta Y^2}{D}\right)W .
 \end{aligned}
\end{equation}
Indeed $D''/4=2\beta Y^2+\beta P$ and
$(D')^2/(16D)=\beta Y^2P^2/D$. In particular the potential lies in
$[2,2+C\beta]$, since $Y^2/D=(P+c)/(1+P^2)\le2$.

Choose the ideal initial vector $(V_i,U_i)$ equal to the actual
central vector at activation. Where $W>0$ let $Z=W_s/W$ and
$r=U_i/V_i$. The transformation gives
\begin{equation}\label{g:slope}
 r=\frac{PP'}{2D}-\frac{Z}{\sqrt D}.
\end{equation}
For a positive history, $V_i(0)=1$ and the basis $e,f$ gives
$\varepsilon U_i(0)=v_e/R_*-l_*d_*/R_*^2$. Hence
\[
 Z(0)=-v_e/\varepsilon+\frac{d_*Q_*}{2R_*}>0 .
\]
The positive part of $v_e/\varepsilon$ is at most
$C(G+1)R_*^2/(h_*\varepsilon)=\fr$ by \eqref{g:endpoint},
whereas $d_*Q_* /(2R_*)\asymp N^{-1/2}$. In the case $t_0=0$,
\eqref{g:zero} gives $Z(0)=0$. Thus $W(0)>0$ and $W_s(0)\ge0$
in both cases. Equation \eqref{g:potential} preserves positivity
and gives $W_s>0$ for $s>0$.

Put $A_i=W(0)+W_s(0)$. We have $C^{-1}\le A_i\le CN^C/\varepsilon$.
The integrand in \eqref{g:clock} is bounded by $C/(1+z^2)$,
uniformly in $c$, so $s(S)\le CN$. Integrating over $[-1,0]$
gives $s(t)\ge N/2$ whenever $Y(t)\ge0$. In particular $s_1\ge N/2$.
Comparison with the solutions of $W_{ss}=\mu^2W$ for
$\mu=\sqrt2$ and $\mu=\sqrt{2+C\beta}$ with the same initial data yields
\begin{equation}\label{g:growth}
 C^{-1}A_i\ee^{\sqrt2s}\le W(s)\le C A_i\ee^{\sqrt2s},
 \qquad Z(s)=\sqrt2+O(\beta+\ee^{-2s})\qquad(s\ge1).
\end{equation}
For the first estimate the comparison follows by the positive
kernel $\sinh(\mu(s-z))/\mu$ for $z\le s$ and uses $\beta s=O(N^{-1})$.
For the second, the equation for $Z$ has right hand side equal to
the potential minus $Z^2$. Its lower and upper comparisons are
$\sqrt2\tanh(\sqrt2s)$ and $\mu\coth(\mu s)$ with
$\mu=\sqrt{2+C\beta}$. The latter allows any finite initial slope.

\subsection{Uniform comparison of the propagators}

Use the ideal matrix $T$ also on the actual vector $(V,U)$. Its
second transformed component is an independent coordinate. The
matrix difference of the two transformed systems is $\fr$, since
it is obtained by conjugating the difference in the original
generators by $T$ and multiplying by $\sqrt D$. Each of
$T,T^{-1},\sqrt D$ has polynomial norm in $N$ and the terms from
differentiating $T$ cancel in the difference. By \eqref{g:potential},
both generators take the form
\[
 \begin{pmatrix}0&1\\2&0\end{pmatrix}+E(s),
 \qquad \|E(s)\|\le C\beta+|\fr|.
\]
The displayed constant matrix has distinct eigenvalues
$\pm\sqrt2$. Variation of constants followed by Gronwall's
inequality, after division by $\exp(\sqrt2(s-s'))$, gives
\[
 \|\mathcal U_a(s,s')\|+\|\mathcal U_i(s,s')\|
     \le C\ee^{\sqrt2(s-s')}\qquad(0\le s'\le s\le s(S))
\]
for the actual and ideal propagators, since $\int_0^{s(S)}\|E\|\,\dd s$
is bounded. The difference formula now gives
\begin{equation}\label{g:relative}
 \begin{aligned}
 \|\mathcal U_a(s,s')-\mathcal U_i(s,s')\|
 &\le C\int_{s'}^s\ee^{\sqrt2(s-z)}|\fr|\,
                                  \ee^{\sqrt2(z-s')}\,\dd z\\
 &\le |\fr|\ee^{\sqrt2(s-s')}.
 \end{aligned}
\end{equation}
The common $O(\beta)$ perturbation of the constant matrix cancels
in the integrand. This cancellation permits polynomial changes
of coordinates in the error estimate.

The transformed initial discrepancy is $\fr$ by \eqref{g:small}.
It follows from \eqref{g:relative} that
\[
 T\binom{V}{U}=\binom{W}{W_s}+\fr\, A_i\ee^{\sqrt2s}.
\]
For $s\ge1$ we may divide by $W$ using \eqref{g:growth}. Inverting
the transformation and using \eqref{g:normal} then gives
\begin{equation}\label{g:relativevector}
 \begin{gathered}
 V=D^{-1/4}W(1+\fr)>0,\qquad r_a=U/V=r+\fr,\\
 |v|/V=1+\fr,\qquad |m|/s_0=\sqrt D+\fr .
 \end{gathered}
\end{equation}
Here $r$ is bounded by \eqref{g:slope} and \eqref{g:growth}, and
$W_3/V=-(P_a r_a+Q_a)/N_a$ grows at most polynomially.
On the whole forward interval, including $s<1$, we use the
undivided vector estimate
\begin{equation}\label{g:undivided}
 |m|\,|v|\le C N^C s_0 A_i\ee^{\sqrt2 s}.
\end{equation}
This estimate does not require any upper bound on the initial
ratio of the two transformed components.

For the operator norm in Proposition~\ref{prop:packet}, pass
between $R^TF^{-1}v$ and $v$ by $FR$ and its left inverse.
These maps cost at most $\kt^C$ by \eqref{eq:parent}. In frame
coordinates passage to $(V,U)$ costs at most $C/\varepsilon$,
and reconstruction uses \eqref{g:normal}. Including $T,T^{-1}$
gives the claimed prefactor $(N\kt/\varepsilon)^C$ multiplying
$g(t)/g(t')$. These possibly large basis changes are used only
for this operator bound.

\subsection{Pressure sign, vorticity and amplitude}

For $Y\ge\sqrt c$ we have $s\ge N/2$, $P\ge0$ and $Z>0$.
The quantity determining the pressure sign is
\begin{equation}\label{g:j}
 j=P+\beta+Qr
   =P+\beta-\frac{2\beta Y^2P}{D}
              +\frac{2\sqrt\beta\,YZ}{\sqrt D}
   \ge P/2+\beta .
\end{equation}
Indeed $Y^2/D\le2$ and $\beta\le 2/N^2$. By \eqref{g:pressure}
and \eqref{g:relativevector}, $(m\cdot Mv)/(s_0aV)=j+\fr$.
The margin $\beta\ge 1/(2N^2)$ ensures strict positivity even at
the crossing $P=0$.

On the same interval,
\begin{equation}\label{g:product}
 |m|\,|v|=s_0 D^{1/4}W(1+\fr).
\end{equation}
The factors $D^{1/4}$ and $W$ are increasing there. The extension
from $t_1$ to $S$ changes $\tau$ by
$2aL_{N^2}/\varepsilon=O(N^6\sqrt{h_*/h_+})=\fr$.
The changes of $s,Y$ are also $\fr$, and $Z$ is bounded on the
extension. Thus \eqref{g:product} is at most $(1+o(1))A_*$
uniformly on this interval. At the target it gives
\[
 A_*\ge C^{-1}s_0 A_i \ee^{\sqrt2s_1}.
\]
Since $s_0^{-1}\le(N\kt)^C$ and $\log\kt=o(N)$, the right hand
side exceeds $\ee^{\gamma_0N}$ for a fixed small $\gamma_0>0$.

For $Y\le2$ the remaining time in the $s$ variable satisfies
\[
 s_1-s\ge\frac1{\sqrt\beta}\int_2^3
             \frac{\dd z}{\sqrt{1+(z^2-c)^2}}
           \ge\frac1{\sqrt{82\beta}}\ge\frac N{\sqrt{164}} .
\]
Dividing \eqref{g:undivided} by the target lower bound proves the
first estimate of \eqref{g:handoff}, with $\gamma_0$ decreased
if needed. Throughout a positive history, \eqref{s:history} and
the bound on $F^{-1}$ give $|m|\,|v|\le(N\kt)^C$. This proves the
history bound in \eqref{g:ratio} after a further fixed decrease of
$\gamma_0$. The case $t_0=0$ already follows from $Y(t_0)\le2$.
These estimates cover the whole window and give the constant
$10$ in \eqref{g:ratio} for large $N_0$.

For $Y\ge2$ the component of the new vorticity along the incoming
direction has the sign of
\[
 \frac{\nu\cdot(m\times v)}{s_0 V}
       =P_a-\varepsilon^2Q_a r_a=P+\fr\ge 2.
\]
In particular $\nu\cdot(m\times v)\ge C^{-1}|m|\,|v|$ there,
since $P\ge3$. If $N^2/2\le Y\le Y(t_1)$, then
$D(t)^{1/4}\ge C^{-1}D(t_1)^{1/4}$ and
\[
 0\le s_1-s\le\frac C{\sqrt\beta}
                 \int_{N^2/2}^{\infty} z^{-2}\,\dd z\le C/N .
\]
Integrating the bound on $Z$ gives $W(s)\ge\ee^{-C/N}W(s_1)$.
Together with \eqref{g:product} this proves the remaining claims
of \eqref{g:handoff}.

Finally $\delta h_+\le1$ by \eqref{eq:scales}. Consequently
$\alpha=\delta h_+/A_*\le\ee^{-\gamma_0N}$ and
\[
 \sup_{[t_0,S]}\alpha g
 \le C(s_0 A_i)^{-1}
       \exp\big(\sqrt2(s(S)-s_1)\big)\le (N\kt)^C .
\]
At the central particle $\chi=1$ and $f_\delta'(0)=1/\delta$, so
\eqref{eq:grad} has the prescribed leading matrix at $t_1$.

\subsection{Transfer to the next frame}

Evaluate all quantities now at $(t_1,0)$. The current parent
becomes the older flow in the following stage. Its gradient $M$
therefore enters both new couplings. Put $w_a=W_3/V$ and write
$(T_p,T_q,T_\nu)$ for the components of $M(v/V)/a$ in the
incoming frame. From \eqref{eq:frame} and \eqref{g:variation},
\[
 (T_p,\varepsilon T_q,T_\nu)=(1,r,\beta)+\fr .
\]
In the first and third components the errors from the transverse
entries of $B$ are $O(\varepsilon N^C G)$. In the middle component
the scaled shear term is $\varepsilon^2 h r_a/a=r+\fr$.
The cross product of $m/s_0$ and $v/V$ has components
\[
 \big(\varepsilon^2 Q_a w_a-N_a,\quad
       \varepsilon(N_a r_a-P_a w_a),\quad
 P_a-\varepsilon^2 Q_a r_a\big).
\]
In each dot product with $m/s_0$ or this cross product, $T_q$
occurs multiplied by $\varepsilon$. Thus the absolute errors
remain $\fr$ even if $T_q$ itself is large. Using
$w_a=-(P_a r_a+Q_a)/N_a$, we obtain
\[
 \begin{aligned}
 \frac{a_+}{a}&=\frac{j}{\sqrt D}+\fr,\\
 \frac{\nu_+\cdot Mq_+}{a}
    &=\frac{H_{\rm tr}}{\sqrt D}+\fr,\qquad
 H_{\rm tr}=-1+\beta P+Dr^2+PQr .
 \end{aligned}
\]
Here the normalizations use \eqref{g:relativevector}. Since
$P\asymp N^4$, \eqref{g:j} gives a positive lower bound for
$a_+/a$, whence $\beta_+=H_{\rm tr}/j+\fr$. Completing the square
with \eqref{g:slope} gives
\[
 Dr^2+PQr=Z^2-\frac{P^2Q^2}{4D},\qquad
 H_{\rm tr}=Z^2-1-\beta c+\frac{\beta Y^2}{D}.
\]
This cancellation preserves the sign and size of the small
transverse coupling.

At $Y=N^2-\sqrt N$, \eqref{g:growth} gives
$Z=\sqrt2+O(\beta+\ee^{-2s_1})$ and hence $H_{\rm tr}=1+O(N^{-2})$.
Dividing \eqref{g:j} by $\sqrt D$ yields
\[
 \frac{j}{\sqrt D}
   =1+O\big(Y^{-4}+\beta Y^{-2}+\sqrt\beta\,Y^{-3}\big)
   =1+O(N^{-6}).
\]
Moreover $j/P=1+O(N^{-6})$ and
$P/N^4=1-2N^{-3/2}+O(N^{-3})$. Thus
$\beta_+N^4=1+2N^{-3/2}+O(N^{-2})$. This proves
\eqref{g:transfer} and completes the proof of
Proposition~\ref{prop:rays}.

\section{Iteration of exact solutions}\label{sec:iteration}

\subsection{A smooth base with uniform bounds}
Take a fixed oriented orthonormal frame $(p,q,\nu)$ and define
\[
 B_b=(p+N_0^{-2}\nu)q^T,\qquad
 u_b(x)=\curl_x\big[-\tfrac13\chi_b(x)\, x\times(B_bx)\big] .
\]
Here $\chi_b$ is an even Gevrey class two cutoff equal to one near
zero and supported in the unit ball. Since $\tr B_b=0$, the identity
$\curl(x\times B_bx)=-3B_bx$ gives $u_b=B_bx$ in the core. The
velocity is odd and divergence free. Its norms of every fixed
Sobolev order are uniformly bounded in $N_0$. The base solution
therefore exists on a common interval with uniformly bounded first
velocity derivatives, pressure Hessian and their first spatial
derivatives, by local theory and the pressure projection. On this
interval $\dot M=-M^2-H$ along each trajectory.

We also need a common all-order bound of the form
\eqref{eq:parent}. We give its short-time proof to avoid assuming a
quantitative lifespan in a Gevrey class. Use the norm of
\eqref{c:norms} at unit spatial scale with reference matrix $I$,
choosing $r>0$ sufficiently small that
$\mathcal X(\nabla u_b)\le C$ uniformly in $N_0$ and in the cutoff
$m\ge4$. This is possible by the cutoff construction and compact
support. Write $F=I+D$ for the base deformation in the original
labels. Differentiating the determinant and using the Cauchy invariant
gives
\[
 \tr D_t=\tr(D_t(I-F^{-1})),\qquad
 \ax\as D_t=\curl u_b-\ax\as(D^TD_t).
\]
The cofactor formula and Lemma~\ref{c:algebra} bound
$\mathcal X(I-F^{-1})$ by $C(\mathcal X(D)+\mathcal X(D)^2)$.
Thus \eqref{c:divcurl} with $J=I$ gives $\mathcal X(D_t)\le C$
while $\mathcal X(D)$ is below a sufficiently small fixed threshold.
Integrate from $D(0)=0$ to keep the norm strictly below this
threshold on a common shorter interval. This argument uses only
finite Sobolev derivatives before passing to the limit.

At the next time derivative,
\[
 \begin{aligned}
 \tr D_{tt}&=\tr(D_{tt}(I-F^{-1}))
              -D^2\det(F)[D_t,D_t],\\
 \ax\as D_{tt}&=-\ax\as(D^TD_{tt}).
 \end{aligned}
\]
In the first line $D^2\det$ is the second differential of the
determinant. It is linear in $F$ and quadratic in $D_t$. Separate
$F=I+D$, use the algebra bound for the term containing $D$, and
absorb the terms with $D_{tt}$ as before. This gives
$\mathcal X(D_{tt})\le C$. Monotone convergence, shrinking the
radius to place time suprema inside the sum, and the zero-order
energy argument at the end of Section~\ref{sec:correction} now
give \eqref{eq:parent} with a fixed base independent of $N_0$.

\subsection{The first shear and the boundary parameters}
Let $h_b=\exp(N_0^{1/4})$ and $S_b=2L_{N_0}$. For $N_0$ large
the base exists with the preceding bounds on $[0,S_b]$. Apply
Proposition~\ref{prop:packet} to it with
\[
 \begin{gathered}
 t_0=L=0,\qquad n=p,\qquad v(0)=q,\qquad
 \ell_b=r_c=h_b^{-1},\qquad \delta_b=h_b^{-2},\\
 \alpha_b=\delta_b h_b,\qquad k_b=\exp(N_0^{3/8}),
 \qquad \mathcal P_b=\exp(3N_0^{1/4}).
 \end{gathered}
\]
Use the global initial strain bound and $B_c=0$ for this application.
Condition \eqref{eq:coerc} holds because $S_b\to0$. The forward
propagator has a uniform bound since \eqref{eq:ray} has bounded
coefficients, as do $F^{\pm1}$. Thus $g=1$ is admissible.
Throughout the support $m\cdot Mv>1/2$ for large $N_0$.
Indeed at the center initially this scalar is one. The spacetime
variation is $O(\ell_b+S_b)$ by the uniform base estimates.
The frequency requirement will be verified below together with the
other stages.

Denote the resulting exact solution by $U_{-1}$. The initial
perturbation is supported in $|a|\le r_c/2$ by \eqref{eq:data}
and $L=0$. Its leading central gradient at zero time is $h_bqp^T$.
On $[0,S_b]$ the central leading matrix is
$h(t)q(t)p(t)^T$ with $p=m/|m|$, $q=v/|v|$,
$h=\alpha_b|m||v|/\delta_b$. It satisfies \eqref{eq:normalized}
with the base solution as older flow. The initial couplings are
exactly $a=1$ and $\beta=N_0^{-2}$, since the older gradient is
$B_b$. The error in \eqref{eq:frame} is $O(k_b^{-1/4})$.
By \eqref{eq:hess} the largest eigenvalue of the pressure Hessian
increases by at most $C(h_b^{-1}+k_b^{-1/4})$. On the positive
lobe the leading term is negative semidefinite, and on the negative
lobe $|f'_{\delta_b}|\le C$. The absolute velocity gradient and pressure Hessian
bounds for the seed are both $O(h_b)$.

For all later applications fix $K_+$ above the uniform base upper
bound for the pressure Hessian by one, and $B_e$ above the uniform
base norm of the initial strain by one. Fix also
\begin{equation}\label{eq:penalty}
 B_c=C_M h_b+2,\qquad L=C_1B_c,\qquad r_c=h_b^{-1}.
\end{equation}
Then $B_cr_c^3=O(h_b^{-2})$, so the left side of
\eqref{eq:coerc} is smaller than $1/2$ even at $S_b$.
We verify below that the one-sided matrix bounds continue to hold.

\subsection{Recursion and uniformity of the constants}
Write $N_j=N_0^{2^j}$ and start with $t_0=0$. In applying
Sections~\ref{sec:setup} and \ref{sec:rays} at stage $j$, the local
symbols $t_0,t_1$ there stand for the global times $t_j,t_{j+1}$.
Use $N=N_j$, set $t_{j+1}$ by \eqref{eq:times}, and let
$S_j=t_{j+1}+2L_{N_{j+1}}$, with $S_{-1}=S_b$. The exact parent
is $U_{j-1}$ on $[0,S_{j-1}]$, and the new solution $U_j$ is
constructed on $[0,S_j]$. The notation $h_{*,j},h_{+,j},k_j,\ell_j$
and likewise for other scales refers to \eqref{eq:scales} at $N_j$.
In particular $k_{-1}=k_b$.

To check all polynomial hypotheses, take once and for all $d_0=200$
and set $\mathcal P_j=\exp(N_j^{5/8})$. The input deformation bound
has base $\kt^{100}$. The fixed powers of $N,\kt,\varepsilon^{-1}$
in Proposition~\ref{prop:rays} have logarithm
$O(N^{3/8}+\log N)$. For every positive activation time
$t_j\ge L_{N_0}/8$, and for all $j$ we have $S_j^{-1}\le 8/L_{N_j}$. The penalty in
\eqref{eq:penalty} is fixed after seeding. Together with
$\ell^{-1}=\delta^{-1}=\mathcal P_j$ these bounds fit the budget
$\mathcal P_j^{d_0}$ for all large $N_0$. The same $d_0$ works for
the seed. With $Q,k_0$ from Proposition~\ref{prop:packet},
\[
 \frac{Q\log\mathcal P_j}{\log k_j}=Q N_j^{-1/8},\qquad
 \frac{Q\log\mathcal P_b}{\log k_b}=3Q N_0^{-1/8}.
\]
Both ratios are at most $1/1024$ and all frequencies exceed $k_0$
once $N_0$ is sufficiently large. The constants $C_d$ for arbitrary
fixed derivatives do not enter this choice.

At the start of a step the two one-sided bounds and the incoming
frame hold for the parent. For the first step these properties
were established for $U_{-1}$. Choose the data of
Proposition~\ref{prop:rays} on the parent and use
Proposition~\ref{prop:packet}. The first
inequality of \eqref{g:ratio} and $\alpha=\delta h_+/A_*$
bound the leading gradient increment by $10h_+$ and the leading
pressure Hessian increment in norm by $20 C_Mh_*h_+$. These
give the two global bounds for the next stage after adding the
parent and the small remainders. Indeed $h_*/h_+\to0$ and
$G/h_+\to0$.

For the one-sided estimates, use \eqref{g:ratio} and
\eqref{g:handoff}. Up to activation and for $Y\le2$ before the
target the absolute increment in the leading pressure Hessian is at
most $Ch_*h_+\ee^{-\gamma_0N}$. Throughout the remaining window
$Y\ge\sqrt c$. The scalar $m\cdot Mv$ is then positive.
Where $f_\delta'\ge0$ the leading term decreases the Hessian
in the quadratic-form order. Where $f_\delta'<0$, the bound
$f_\delta'\ge-C$ gains the factor $\delta$. Thus an upper bound on
the increase of the largest eigenvalue at this step is
\begin{equation}\label{eq:cost}
 Ch_*h_+\big(\ee^{-\gamma_0N}+\delta\big)+C k^{-1/4}.
\end{equation}
The history estimate is particularly useful at a common physical
point. Uniformly in $j$, it gives
\begin{equation}\label{eq:tail}
 \sup_{0\le t\le t_j}\|\nabla(U_j-U_{j-1})(t)\|_\infty
 \le d_j:=C\big(h_{+,j}\ee^{-\gamma_0N_j}+k_j^{-1/4}\big).
\end{equation}
We used surjectivity of the parent map in \eqref{eq:grad}. This
also bounds the change of the initial symmetric gradient.
Both series \eqref{eq:cost} and $\sum_j d_j$ have arbitrarily
small tails starting at $N_0$, since
$\log(h_*h_+)=N^{1/4}+N^{1/2}$ and
$\log\delta^{-1}=N^{5/8}$. After including the seed this leaves
the margins in the choices of $K_+,B_e,B_c$ strict.

At the origin the phase is zero. On $[t_{j+1},S_j]$ the new
frame is given by $p=m/|m|$, $q=v/|v|$ and the new shear by
$h=\alpha|m||v|/\delta$. Equation \eqref{eq:ray} shows that
\eqref{eq:normalized} holds with the current parent as older
flow. Its central gradient satisfies $|\dot M|\le |M|^2+|H|
\le (C_M^2+C_H)h_*^2$, which is the required estimate since
$G_{\rm next}=h_*$. The error in the new central decomposition
is at most $C_E k^{-1/4}$. To keep \eqref{eq:coupling}, use
\eqref{g:transfer} as long as the incoming couplings are in the
specified range. Starting from the exact seed values, we obtain
\[
 |\log a_{j+1}|\le 2C\sum_{i=0}^j N_i^{-6}<\log 2,\qquad
 |\beta_{j+1}N_{j+1}^2-1|\le C N_j^{-3/2}<1/2 .
\]
The first bound follows by summing logarithms. The second is a
new estimate at each step. This closes the induction.

For clarity, the constants can be chosen without circularity.
Fix the cutoffs, $d_0$, and the packet constants first. The bound
$10$ in \eqref{g:ratio} is absolute. Choose $C_M$ larger than twice
the leading gradient constant and the uniform seed and base constants.
Choose $C_H$ larger than twice the resulting absolute pressure
constant and the seed and base constants. Choose $C_B$ above
$C_M^2+C_H$ and the base derivative bound, and $C_E$ above the
uniform error constant. All intermediate estimates in the ray proof
may now depend on these choices. Finally enlarge $N_0$ to meet the
frequency conditions, the ray thresholds and the strict summability
bounds above. The quantities in \eqref{eq:penalty} are explicit
functions of $N_0$ already included in this verification.

\subsection{The time intervals and a single initial velocity}
The strictly increasing $t_j$ are bounded by $S_b$. As
$S_j-t_{j+1}\to0$ and $S_j$ decreases strictly, we have
\begin{equation}\label{eq:limits}
 0<T=\lim_j t_j=\lim_j S_j<S_i\qquad(i\ge-1).
\end{equation}
More quantitatively, $L_{N_{j+1}}/L_{N_j}\to0$ gives
\begin{equation}\label{eq:remaining}
 L_{N_j}/8\le T-t_j\le L_{N_j}
\end{equation}
by summing the bounds for consecutive activation times, with
successive ratios at most $1/2$. Every finite-stage solution is smooth
on a neighborhood of $[0,T]$ in forward time.

For any fixed integer $d\ge0$, use \eqref{eq:data} and
\eqref{g:gain}. The two parts of $U_j(0)-U_{j-1}(0)$ have
$H^d$ norms bounded respectively by
\[
 \exp\big(-\gamma_0N+dN^{3/4}+C_dN^{5/8}\big),\qquad
 \exp\big(-2N^{3/4}+C_dN^{5/8}\big).
\]
Both series converge at every fixed order. Their finite prefixes
are smooth regardless of how late the decay starts at that order.
The limit $u_0$ is smooth, odd and divergence free. The support
bound follows from \eqref{eq:data} and the support of the base and
seed. This defines the datum of Theorem~\ref{thm:main}.

\section{Terminal behavior of the solution}\label{sec:terminal}

Write $X_j$ and $\nabla p_j$ for the particle map and pressure
gradient of $U_j$. The estimates below compare velocities at the
same spatial point and particle maps at the same initial label. We
first identify the limit on compact time intervals, then use
different bounds near the terminal time.

\subsection{Existence up to the accumulation time}

\begin{lemma}\label{l:compact}
For every $0<T'<T$ and every integer $m\ge4$, the sequence $U_j$
converges in $C([0,T'],H^m)$ to the smooth solution with initial
velocity $u_0$. In particular $T_{\max}\ge T$.
\end{lemma}

\begin{proof}
Choose $J$ with $t_J\ge T'$. By \eqref{eq:limits} the finite
prefix through $U_{J-1}$ is smooth on $[0,T']$. By
\eqref{eq:tail} every difference of index $i\ge J$ has gradient
bounded by $d_i$ there. Consequently
\[
 \sup_{j\ge-1}\sup_{[0,T']}\|\nabla U_j\|_\infty<\infty .
\]
The initial velocities are bounded in $H^{m+1}$ by convergence
at that order. Applying \eqref{eq:energy} gives a uniform bound
$C_{m,T'}$ on $\|U_j\|_{H^{m+1}}$ throughout $[0,T']$.

Let $\PP$ be the Leray projection. For $w=U_i-U_j$ we have
\[
 \pa_t w+\PP\big((U_i\cdot\nabla)w+(w\cdot\nabla)U_j\big)=0 .
\]
Pair the derivatives through order $m$ with the corresponding
derivatives of $w$. The projection drops out and the undifferentiated
transport coefficient gives zero by incompressibility. In the
commutator the differentiated products are derivatives of
$\nabla U_i$ and $\nabla w$ with at most $m-1$ derivatives
distributed between them. The Sobolev product estimate at order
$m-1>3/2$ bounds their $L^2$ norms by
$C_m\|U_i\|_{H^m}\|w\|_{H^m}$. The other transport term costs
$C_m\|U_j\|_{H^{m+1}}\|w\|_{H^m}$. It follows that
\[
 \sup_{[0,T']}\|U_i-U_j\|_{H^m}
 \le \exp(C_{m,T'}T')\|U_i(0)-U_j(0)\|_{H^m}.
\]
The right hand side tends to zero. Passing to the limit in the
integrated projected equation at order $m-1$ gives Euler with
$\nabla p=-(I-\PP)((u\cdot\nabla)u)$. This also gives convergence
of the pressure gradients and time derivatives in every fixed
Sobolev order by increasing $m$. Uniqueness identifies the limits
for all $T'$ and $m$.
\end{proof}

\subsection{No cancellation during the transition}

\begin{lemma}\label{l:transition}
On $t_j\le t\le t_{j+1}$, with $N=N_j$ and $Y$ as in
\eqref{g:idealray}, the following estimates hold uniformly as
$j\to\infty$.
\begin{align}
 |\omega(t,0)|&\ge(1-o(1))h_{*,j}, \label{t:uniform}\\
 |\omega(t,0)|&\ge c_1 h_{+,j}\qquad (Y\ge N^2/2),
                                      \label{t:late}\\
 |\omega(t_j,0)|&=(1+o(1))h_{*,j}.  \label{t:activation}
\end{align}
Here $c_1>0$ is independent of $j$.
\end{lemma}

\begin{proof}
Keep the incoming frame $p,q,\nu$ of stage $j$ and suppress the
index on the scales. Oddness fixes the central particle at zero
for every flow. For any matrix $w z^T$ the curl of the corresponding
linear velocity is $z\times w$. At the origin the cutoff and the profile in the
leading gradient give $\chi(0)f_\delta'(0)=1/\delta$.
Equations \eqref{eq:frame} and \eqref{eq:grad} thus give
\begin{equation}\label{t:projection}
 \begin{aligned}
 \nu\cdot\omega(t,0)
   &=h(t)+\frac{\alpha}{\delta}\nu\cdot(m\times v)(t,0)+R_j(t),\\
 |R_j(t)|&\le C\left(G+\kt^{-1/4}+k^{-1/4}
                            +\sum_{i>j} d_i\right)=o(h_*).
 \end{aligned}
\end{equation}
Indeed $t\le t_{j+1}\le t_i$ for every $i>j$. Lemma~\ref{l:compact}
and \eqref{eq:tail} therefore permit summation of the remaining
curls at this physical point. The same bound applies to the full
vector remainder before projection.

By \eqref{g:variation}, $h(t)=(1+o(1))h_*$. For $Y\le2$ the
norm of the new curl term is at most $h_+\ee^{-\gamma_0N}=o(h_*)$
by \eqref{g:handoff} and $\alpha/\delta=h_+/A_*$. This includes
activation, proving \eqref{t:activation} with the vector remainder.
For $Y\ge2$ its projection is nonnegative. For $Y\ge N^2/2$ the
same projection is at least $c_0'h_+$. These alternatives prove
\eqref{t:uniform} and \eqref{t:late}.
\end{proof}

The intervals in Lemma~\ref{l:transition} cover $[0,T)$ and
$h_{*,j}\to\infty$. Thus the vorticity at zero tends to infinity
as $t\uparrow T$. A smooth solution on a larger interval would
have a bounded gradient on $[0,T]$ by Sobolev embedding. This and
Lemma~\ref{l:compact} prove \eqref{eq:terminal}.

\subsection{A lower envelope and faster subsequences}

Here $\tau=T-t$ denotes the time remaining, independently of the
scaled time in \eqref{eq:times}. Take $j$ large enough that
$0<\tau<1$ on its interval. Let $b_j$ be the unique time when
$Y=N^2/2$. The variable $x=Y+\sqrt N$ varies linearly from zero
to $N^2$ on $[t_j,t_{j+1}]$. Hence
\[
 t_{j+1}-b_j=(1/2-N^{-3/2})(t_{j+1}-t_j)\asymp L_N .
\]
For $t\le b_j$ in this interval, \eqref{eq:remaining} gives
$\tau\asymp L_N$ and $\log(1/\tau)\le C N^{1/4}$.
Consequently \eqref{t:uniform} gives
\[
 \tau^2|\omega(t,0)|\ge c L_N^2 h_*=16c N^6
                            \ge c'[\log(1/\tau)]^{24}.
\]
On $[b_j,t_{j+1}]$ one has $\tau\ge L_{N^2}/8$ and
$\log(1/\tau)\le C N^{1/2}$. Now \eqref{t:late} gives
\[
 \tau^2|\omega(t,0)|\ge c L_{N^2}^2 h_+=16c N^{12}
                            \ge c'[\log(1/\tau)]^{24}.
\]
At $t=t_j$ we have $\log(1/\tau)\sim N^{1/4}/2$ and
$\tau^2|\omega(t_j,0)|\le C N^6$ by \eqref{t:activation}.
This proves both inequalities in \eqref{eq:envelope}. Yet at $b_j$,
for any fixed real $d>0$,
\[
 (T-b_j)^d|\omega(b_j,0)|
 \ge c_d N^{3d}\exp(N^{1/2}-dN^{1/4}/2)\longrightarrow\infty .
\]
This proves \eqref{eq:fast}. The two behaviors occur at comparable
remaining times within each stage.

\subsection{The terminal velocity}

Set $\lambda_j=\ell_j/k_j$. In view of \eqref{eq:limits} we can
apply \eqref{eq:mapdiff} on the entire closed interval $[0,T]$.
For $w_j=U_j-U_{j-1}$ we obtain
\begin{equation}\label{t:size}
 \begin{aligned}
 \sup_{[0,T]}\big(\|w_j\|_\infty+
             \|X_j-X_{j-1}\|_\infty\big)
 &\le \lambda_j\mathcal P_j^C
 \le \exp(-N_j^{3/4}+C N_j^{5/8}),\\
 \sup_{[0,T]}\|\nabla w_j\|_\infty&\le C h_{+,j}.
 \end{aligned}
\end{equation}
The last bound follows from \eqref{eq:grad} and \eqref{g:ratio}.
The elementary interpolation inequality
\[
 [w_j]_{C^{0,\sigma}}\le
 (2\|w_j\|_\infty)^{1-\sigma}\|\nabla w_j\|_\infty^\sigma
\]
follows by taking the minimum of the uniform and Lipschitz bounds
for a difference. For each fixed $0<\sigma<1$ the logarithm of the
right hand side is at most
$-(1-\sigma)N_j^{3/4}+O_\sigma(N_j^{5/8}+N_j^{1/2})$.
The increments are summable in $C([0,T],C^{0,\sigma})$.
By Lemma~\ref{l:compact} the sum with the seed is $u$ on $[0,T)$.
Its terminal value $u_T$ is bounded and odd.

We show directly that the trace fails to be Lipschitz at zero.
The divergence of the preterminal gradients alone would not imply
this. For the outgoing frame of stage $j$ denote the continued
directions on $[t_{j+1},S_j]$ by $p_+(t),q_+(t)$ and the shear
by $h_{\rm out}(t)$. Its value at the left endpoint is $h_+$.
By \eqref{eq:normalized} applied to this frame and the parent bound,
\[
 \left|\log\frac{h_{\rm out}(T)}{h_+}\right|
 \le C h_* L_{N^2}=o(1).
\]
Thus at time $T$ the finite-stage velocity satisfies
\[
 \nabla U_j(T,0)=h_{\rm out}(T)q_+(T)p_+(T)^T+O(h_*+k^{-1/4}).
\]
Also $\|\nabla^2 U_j(T)\|_\infty\le k_j^C$. Indeed
$\nabla U_j\circ X_j=D_a X_{j,t}(D_aX_j)^{-1}$.
Differentiating once more and using the cofactor formula, Sobolev
embedding and the child bound \eqref{eq:parent} proves the claim.

Take $\rho_j=\exp(-N_j)$ and $x_j=\rho_j p_+(T)$.
Taylor's formula at zero gives
\[
 \frac{|U_j(T,x_j)|}{\rho_j}
 \ge (1-o(1))h_{+,j}-C h_{*,j}-C k_j^C\rho_j.
\]
The last term tends to zero since $\log k_j=N_j^{3/4}$.
On the other hand, by \eqref{t:size} and $N_{j+1}=N_j^2$,
\[
 \|u_T-U_j(T)\|_\infty
 \le\sum_{i>j}\lambda_i\mathcal P_i^C
 \le 2\exp(-N_j^{3/2}/2)=o(\rho_j)
\]
for large $j$. This proves \eqref{eq:nolip}.

\subsection{Smooth convergence off the origin}

Fix $r>0$. For $N=N_j$ the parent is odd and
$\|D_aX_{j-1}\|_\infty\le C\kt^C$ by \eqref{eq:parent}.
The whole moving image of the oscillatory support lies in
\[
 X_{j-1}(t,\{|a|\le\ell_j/2\})
 \subset \{|x|\le C\kt^C\ell_j\}\subset \{|x|<r/2\}
\]
for all $0\le t\le T$ and all sufficiently large $j$.
For each fixed $d\ge0$ we may therefore use \eqref{c:exterior}
outside $|x|<r$. The first term there is bounded by
$\exp(-2N^{3/4}+C_dN^{5/8})$. The second is at most
\[
 \exp\big(C_d(N^{3/4}+N^{5/8})-
             c\lfloor k^{1/128}\rfloor\log k/2\big)
\]
by \eqref{c:small}. Both are summable in $j$. Hence the finite
velocities and pressure gradients converge with all spatial
derivatives uniformly on $[0,T]\times\{|x|\ge r\}$. The limits
coincide with the smooth solution and its pressure gradient for
$t<T$ by Lemma~\ref{l:compact}. Continuity up to $T$ in each
uniform spatial norm follows from the same convergence and
continuity for the individual stages. Applying the equation to
each velocity gives the assertion for $\pa_t u$ as well.

\subsection{The terminal particle map}

By \eqref{t:size} the maps $X_j$ converge uniformly on
$[0,T]\times\R^3$ in differences from the identity. Put
$A_j(t,\cdot)=X_j(t,\cdot)^{-1}$. Volume preservation and the
cofactor formula give $\Lip A_{j-1}\le C\kt^C$. For every $x$
write $x=X_j(t,a)$ and apply $A_{j-1}(t,\cdot)$ to the pair
$X_j(t,a),X_{j-1}(t,a)$. This gives
\[
 \sup_{[0,T]}\|A_j-A_{j-1}\|_\infty
 \le C\kt^C\lambda_j\mathcal P_j^C .
\]
The right hand side is summable. Call the two continuous limits
$X,A$. At each fixed point the identities $X_j\circ A_j=\id$
and $A_j\circ X_j=\id$ pass to the limit by uniform convergence
of the outer maps and continuity of their limits. Thus $X$ and
$A$ are mutually inverse at all times, including $T$. Uniform
convergence as $t\uparrow T$ follows by approximation by one
finite stage, whose maps and inverses are continuous in time
uniformly in space by the trajectory equation and the inverse
derivative bound. On each interval $[0,T']$ with $T'<T$ the
integral trajectory equation passes to the limit by
Lemma~\ref{l:compact}. Uniqueness identifies $X$ with the
particle map of $u$ there.

Oddness gives $X(t,0)=0$. For any fixed $a\ne0$, injectivity and
compactness of $[0,T]$ give $\min_{[0,T]}|X(t,a)|>0$.
The exterior bounds then control the velocity gradient along
this entire trajectory. At label zero it is unbounded by
\eqref{eq:terminal}. This completes the proof of
Theorem~\ref{thm:main}.\hfill $\square$

\section*{Disclosure}
OpenAI's ChatGPT was used throughout the preparation of this
manuscript, including the formulation of the terminal estimates,
development and checking of the proposed arguments, and drafting
of the text. The proof presented here has not undergone independent
peer review or formal verification.


\begin{thebibliography}{9}

\bibitem{ABC}
L.~Alp\"oge, T.~Buckmaster, and M.~P.~Coiculescu,
\emph{Finite-time singularity formation for the three-dimensional
Euler equations}, preprint (2026),
\href{https://arxiv.org/abs/2611.26772}{arXiv:2611.26772}.

\bibitem{MB}
A.~J.~Majda and A.~L.~Bertozzi,
\emph{Vorticity and Incompressible Flow},
Cambridge Texts in Applied Mathematics, vol.~27,
Cambridge University Press, Cambridge, 2002.

\bibitem{O}
OpenAI, \emph{Finite time blowup for the Euler equation},
\href{https://cdn.openai.com/pdf/315b36cd-ec98-4023-8342-93345194ece1/euler.pdf}{preprint} (2026).

\bibitem{ZF}
V.~Zheligovsky and U.~Frisch,
\emph{Time-analyticity of Lagrangian particle trajectories in ideal
fluid flow}, J. Fluid Mech. \textbf{749} (2014), 404--430,
\href{https://doi.org/10.1017/jfm.2014.221}{doi:10.1017/jfm.2014.221}.

\bibitem{Z}
F.~Zheng, \emph{Finite-time blowup of the Euler equation without
forcing}, preprint (2026),
\href{https://arxiv.org/abs/2610.02509}{arXiv:2610.02509}.

\end{thebibliography}
\end{document}